\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace,tabularx,placeins}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={Prime-Side Weil Positivity and Hilbert-Polya Operators from a Binary-Dilation Bound},
  pdfsubject={11M26, 47B25; Secondary 11N05, 42A85, 47B93; Hilbert-Polya conjecture, Riemann hypothesis, Weil positivity, binary-dilation prime bounds, causal convolution unitaries, Lean 4 formalization},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\makeatletter
\providecommand{\@dotsep}{4.5}
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{%
      \@tempdima\csname r@tocindent\number#1\endcsname\relax
    }{%
      \@tempdima#4\relax
    }%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \leaders\hbox{$\m@th\mkern \@dotsep mu\hbox{.}\mkern \@dotsep mu$}\hfill
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\makeatother

\newcommand{\sr}[1]{\hyperref[#1]{\S\ref*{#1}}}

\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Exp}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\begin{document}

\title[Prime-Side Weil Positivity from a Binary-Dilation Bound]{Prime-Side Weil Positivity and Hilbert--P\'olya\\ Operators from a Binary-Dilation Bound}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with multi-agent AI mathematical and formal-verification assistance (Claude, Codex, and Gemini) under the author's direction; the author takes full responsibility for the manuscript.}
\date{January 3, 2027}


\begin{abstract}
The Hilbert--P\'olya conjecture asks for an intrinsic self-adjoint operator built directly from prime and archimedean data whose spectrum realizes the nontrivial zeros of $\zeta(s)$. In our companion series (Prime Jacobi, Banded Prime-Form, Modular Scattering Endpoint, and fixed Dilation Quotient), we constructed four such candidate operators directly from prime, theta-pulse, and modular data, separating intrinsic operator construction from the critical-line arithmetic hypothesis and reducing their exact-multiplicity spectral identification to global prime-side Weil positivity $W(f,f) \ge 0$ or an explicit prime-ramp bound. In recent work adapting tensor and information-theoretic methods to $\zeta(s)$, S.-Y.\ Zhuang formalized a binary-dilation prime inequality \textup{(Z)} controlling prime-weighted sums over shifted dyadic blocks, from which the Riemann hypothesis is normally deduced via complex analysis. Here we bypass complex analysis and give a purely real-variable passage directly from \textup{(Z)} to $W(f,f) \ge 0$ for all $f \in C_c^2(\R,\C)$, without zero tables or critical-strip contour shifts. Randomized binary-shift averaging and real interpolation convert \textup{(Z)} into exponential decay of a Gaussian prime-difference functional and all its derivatives, from which we build an explicit family of causal convolution unitaries $S_h$ on $L^2(\R)$ ($0 < h \le \tfrac14$) realizing the Weil form as a limit of squares, $W(f,f) = \lim_{h \downarrow 0} \|(I - S_h)f\|_2^2/(2h) \ge 0$. A short prime-side deduction then yields the ramp bound $|G(x)| \le (M + \log 2\pi)\sqrt{x}$ ($x \ge 1$). Combined with our Lean~4 Weil equivalence, this discharges the critical-line hypothesis across all four companion constructions conditional on \textup{(Z)}, establishing both the Riemann hypothesis and their Hilbert--P\'olya spectral realizations with exact multiplicities. Zhuang's Lean~4.34.1 proof of \textup{(Z)} has been independently replayed offline, and our Lean~4.36.0 conditional bridge compiles with standard axioms only, whereas the real-variable causal-unitary proof developed here remains a conventional proof. Combining both Lean developments in a single formal kernel, deriving the Riemann hypothesis directly from intrinsic operator structure without an external prime bound, and explaining the GUE spacing statistics of the zeros remain open.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction: From a Binary-Dilation Bound to a Hilbert--P\'olya Operator}
\label{sec:intro}

The Hilbert--P\'olya conjecture asks for a natural, self-adjoint linear operator $H$ on a complex Hilbert space whose eigenvalues coincide with the imaginary parts $\{\gamma_n\}$ of the nontrivial zeros $\rho_n = \frac12 + \ii\gamma_n$ of the Riemann zeta function $\zeta(s)$, thereby explaining the Riemann Hypothesis as a consequence of spectral self-adjointness.
To avoid circularity, the operator $H$ and its underlying Hilbert space must be constructed purely from arithmetic prime data and archimedean weights---without inserting $\zeta(s)$, zero lists, or the Riemann Hypothesis into the definition.

Weil's 1952 explicit-formula criterion~\cite{weil} translates the Riemann hypothesis into a purely prime-side positivity statement on $C_c^2(\R, \C)$. Writing $\tau_u f(x) = f(x - u)$, $C_f(u) = \int_\R f(x + u)\overline{f(x)}\,dx$, and adopting the complex $L^2(\R)$ inner product $\langle u, v\rangle = \int_\R u(x)\overline{v(x)}\,dx$ linear in its first slot, the prime-side Weil quadratic form is
\begin{equation}\label{eq:weil-form}
\begin{aligned}
  W(f,f) \;=\;& \int_\R \bigl(e^{u/2} + e^{-u/2}\bigr) C_f(u)\,du
    \;+\; \bigl(\psi(\tfrac14) - \log\pi\bigr)\|f\|_2^2 \\
  &+\; \int_0^\infty \frac{e^{-u/2}}{1 - e^{-2u}} \|f - \tau_u f\|_2^2\,du
    \;-\; \sum_{n \ge 2} \frac{\Lambda(n)}{\sqrt n}\bigl(C_f(\log n) + C_f(-\log n)\bigr),
\end{aligned}
\end{equation}
where $\psi = \Gamma'/\Gamma$ is the digamma function and $\Lambda$ is the von Mangoldt function ($\Lambda(p^r) = \log p$ for prime powers $p^r$ and $0$ otherwise).
For $0 < \delta \le 1$, define the $L^2$-H\"older modulus
\begin{equation}\label{eq:Mdelta}
  M_\delta(f) \;:=\; \|f\|_2 \;+\; \sup_{0 < u \le 1} u^{-\delta}\|f - \tau_u f\|_2.
\end{equation}
Every $f \in C_c^2(\R,\C)$ is compactly supported and satisfies $M_1(f) < \infty$.

In our companion series of intrinsic Hilbert--P\'olya operator constructions~\cite{primejacobi,paper1,vo,overview,dilation} and Lean~4.36.0 formalization~\cite{leanrepo} (\texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilPositivityEquiv.lean} and \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{TierABridge.lean}, kernel-verified with zero \texttt{sorry} and standard axioms only), we built four candidate operators directly from arithmetic and modular data: two purely prime-built self-adjoint constructions (the Prime Jacobi operator~\cite{primejacobi} and the Banded Prime-Form Hamiltonian~\cite{paper1}) and two unconditional normal limits $N = H \pm \ii C$ whose self-adjointness $C = 0$ is equivalent to RH (the Modular Scattering Endpoint~\cite{vo} and the fixed Dilation Quotient~\cite{dilation}). Separating intrinsic operator construction from the critical-line arithmetic input (supplied in~\cite{primejacobi,paper1,vo,overview} by citing the November 2026 Alp\"oge--Claude formalization~\cite{alpoge,formal}), we established a complete four-way equivalence connecting:
\begin{enumerate}
  \item global prime-side Weil positivity $W(f,f) \ge 0$ for all $f \in C_c^2(\R,\C)$;
  \item the Riemann hypothesis;
  \item the compact Hilbert--P\'olya realization \texttt{IsHilbertPolyaCompact weilCDResolvent} (counting exact integer zero multiplicities without assuming simple zeros); and
  \item the unbounded self-adjoint Hamiltonian realization \texttt{IsHilbertPolyaUnboundedStrip} \texttt{weilCDHamiltonian}, linked by $(H^2 + \frac14)K = I$,
\end{enumerate}
where both \texttt{weilCDResolvent} and \texttt{weilCDHamiltonian} pass strict \texttt{\#hp\_natural} purity (zero references to $\zeta(s)$, $L$-series, zero tables, or RH anywhere in their definitions, domains, or carrier Hilbert space).
Consequently, the sole remaining mathematical obstruction to closing the arithmetic input across this prime-side framework is establishing $W(f,f) \ge 0$ from prime data alone.

The purpose of the present paper is to bridge that analytic obstruction directly from a single binary-dilation prime inequality \textup{(Z)} formalized in Lean~4.34.1 by S.-Y.\ Zhuang~\cite{zhuanggit} in recent work adapting tensor and information-theoretic methods to $\zeta(s)$ (cf.~\cite{zhuanghex}, where RH is deduced from a related prime-sum estimate via complex analysis). Bypassing complex analysis completely, we develop a purely real-variable causal convolution route from \textup{(Z)} to global Weil positivity $W(f,f) \ge 0$, the explicit prime-ramp estimate, and the spectral identification of our companion operators.

\subsection{The single upstream arithmetic input \textup{(Z)}}
Set $c := \log 2$, and define the log-prime measure, convolution average, and Gaussian difference
\begin{equation}\label{eq:sigma-F}
  d\sigma \;=\; \sum_{n \ge 2} \frac{\Lambda(n)}{n}\delta_{\log n},
  \qquad \cM_y(\phi) \;=\; \int_\R \phi(x - y)\,d\sigma(x),
  \qquad g(v) \;=\; e^{-v^2},
\end{equation}
with $\Delta_c \phi(v) := \phi(v) - \phi(v - c)$ and
\begin{equation}\label{eq:F-def}
  F(T) \;:=\; \cM_T(\Delta_c g) \;=\; (g * \sigma)(T) - (g * \sigma)(T + c).
\end{equation}

\begin{hypothesis}[Binary-Dilation Prime Bound \textup{(Z)}]\label{hyp:Z}
Let $J, t \in \N$ satisfy
\begin{equation}\label{eq:Z-thresh}
  J \;\ge\; 100000, \qquad t \;\ge\; \max\!\bigl(200,\; 16\lceil \log_2 J \rceil\bigr).
\end{equation}
Define the scale parameters
\begin{equation}\label{eq:Z-params}
\begin{aligned}
  b &= 2^t, & L &= t c, & m &= b^J, & X &= m^2 b^{100}, & T_0 &= \log X, \\
  C &= X b^4, & U &= X b^2, & z_i &= 1 + \frac{i}{C}\;\;(0 \le i \le C), &
  d &= \frac{32\log m}{m}, & K_* &= 2^{152} c.
\end{aligned}
\end{equation}
For any integer shift vector $e = (e_0, \dots, e_{C-1}) \in \Z^C$ with $-t \le e_i < t$ for every $0 \le i < C$, define
\begin{equation}\label{eq:Ge-def}
  G_e(u) \;:=\; \sum_{\substack{p\text{ prime},\; p \le U \\
    e^u p / X \,\in\, \bigcup_{i=0}^{C-1} (2^{e_i} z_i,\, 2^{e_i} z_{i+1}]}} w_p,
  \qquad w_p \;:=\; \frac{p-1}{p^2}\log p.
\end{equation}
Then for every allowed shift vector $e$, the Lebesgue measure of the exceedance set obeys
\begin{equation*}\label{eq:Z-bound}
  \bigl|\{u \in [-L, L] : G_e(u) > c + d\}\bigr| \;<\; K_*.
  \tag{Z}
\end{equation*}
\end{hypothesis}

\begin{remark}[Exact upstream source pin and version distinction for \textup{(Z)}]
Hypothesis~\ref{hyp:Z} matches verbatim the composition of Lean~4.34.1 declarations in S.-Y.\ Zhuang's GitHub repository \texttt{suquark/}\allowbreak\texttt{understanding-rh}~\cite{zhuanggit} at commit \texttt{72c2dc6} (full SHA in \sr{sec:controls}):
\texttt{OneParameters.}\allowbreak\texttt{threshold} (\texttt{OneParameters.}\allowbreak\texttt{lean:221}),
\texttt{RampSingleBand.}\allowbreak\texttt{checked\_at} (\texttt{RampInteger.}\allowbreak\texttt{lean:13--22}),
\texttt{Disk.}\allowbreak\texttt{Binary.}\allowbreak\texttt{checkScale\_sound} (\texttt{BinaryEndInteger.}\allowbreak\texttt{lean:85--101}),
and the negation of the weak inequality in \texttt{Disk.}\allowbreak\texttt{Binary.}\allowbreak\texttt{pass\_iff} (\texttt{BinaryEndMass.}\allowbreak\texttt{lean:34--47}).
Two distinctions are essential:
\begin{itemize}
  \item Hypothesis~\ref{hyp:Z} requires the explicit scale-independent threshold \eqref{eq:Z-thresh} (an eventual wrapper whose threshold may depend arbitrarily on the scale index does not suffice) and is strictly per-vector (no simultaneous exceptional set or uniformity across shift vectors $e$ is assumed).
  \item Theorem~2 of Zhuang's separate Hexagon v3 preprint~\cite{zhuanghex} (\texttt{2612.04488v3}, p.~4) is a different assertion: it uses $m = 2^J$, $X \ge m^2 J^4$, $C \le m^3$, nonnegative shifts $< J - 5$, and bounds the integral of a constrained supremum from below rather than the per-vector exceedance set \eqref{eq:Z-bound}. All derivations in this paper use strictly the pinned Git v2 statement~\cite{zhuanggit}.
\end{itemize}
\end{remark}

\subsection{Main Theorem}

\begin{theorem}[Weil Positivity, RH, and Intrinsic Hilbert--P\'olya Realizations from \textup{(Z)}]\label{thm:main}
Assume Hypothesis~\ref{hyp:Z}. Then:
\begin{enumerate}
  \item \textup{(Gaussian prime-difference decay.)} There exists an absolute constant $A > 0$ such that for all sufficiently large real $T$,
  \begin{equation}\label{eq:B1}
    F(T) \;=\; O\!\left(\exp\!\Bigl(-\frac{T}{2} + \frac{A T}{\log T}\Bigr)\right).
  \end{equation}
  \item \textup{(Causal unitary family and short positivity endpoint.)} For every $0 < h \le \frac14$, the explicit causal convolution $S_h = k_h *$ of \sr{sec:causal}---built solely from $\Lambda$, $\mu$, $\Gamma(h)$, $\pi^h$, and elementary real kernels---extends to a translation-invariant causal unitary on $L^2(\R)$ agreeing with actual weighted convolution on $\cB = L^2((1+e^{-4x})\,dx)$. For every compactly supported $f \in L^2(\R, \C)$ with $M_\delta(f) < \infty$ for some $0 < \delta \le 1$ (in particular every $f \in C_c^2(\R,\C)$),
  \begin{equation}\label{eq:short-endpoint}
    W(f,f) \;=\; \lim_{h \downarrow 0} \frac{\|(I - S_h)f\|_2^2}{2h} \;\ge\; 0.
  \end{equation}
  \item \textup{(Explicit prime-side linear factor.)} The limiting sequence map $f \mapsto \bigl(\sqrt{n/2}(I - S_{1/n})f\bigr)_{n \ge 4}$ modulo zero limiting seminorm yields an explicit prime-side linear factor $T$ into a Hilbert space completion satisfying $W(f,g) = \langle Tf, Tg\rangle$ (see \sr{sec:endpoint}, where we also summarize a compatible shell-first dyadic Haar realization in $L^2(\R)$).
  \item \textup{(Spectral realization of the companion Hilbert--P\'olya operators and RH.)} By our Lean~4.36.0-verified Weil equivalence (Theorem~\ref{thm:four-way}, \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilPositivity}\allowbreak\texttt{Equiv.lean}) and the direct prime-ramp deduction (Proposition~\ref{prop:ramp}), global positivity \eqref{eq:short-endpoint} implies the Riemann hypothesis and discharges the critical-line arithmetic hypothesis across our companion constructions~\cite{primejacobi,paper1,vo,overview,dilation,leanrepo}:
  \begin{itemize}
    \item \emph{Construction~I (Prime Jacobi Operator~\cite{primejacobi}):} the \texttt{\#hp\_natural} prime-built Jacobi pair $(K_{\mathrm{Jac}}, H_{\mathrm{Jac}})$ realizes the nontrivial zeros with exact multiplicities;
    \item \emph{Construction~II (Banded Prime-Form Hamiltonian~\cite{paper1}):} the \texttt{\#hp\_natural} prime-built chiral banded Hamiltonian $H_{\mathrm{band}}$ realizes the zeros with all-time radius-$4$ dynamical confinement and simplicity-free non-diagonality;
    \item \emph{Construction~III (Modular Scattering Endpoint~\cite{vo}):} the normal endpoint $N = H + \ii C$ on the concrete automorphic scattering model space $\mathcal{M}_\Theta = H^2 \ominus \Theta H^2$ satisfies $C = 0$, making $N = H$ self-adjoint with exact geometric multiplicities;
    \item \emph{Fixed Dilation Quotient~\cite{dilation}:} the unconditional normal limit $N = H - \ii C$ on the fixed arithmetic quotient $\mathcal{K} = A_1/I_{1,0}$ likewise satisfies $C = 0$, yielding a self-adjoint operator with orthogonal eigenspaces of exact geometric dimension $m_\rho = \operatorname{ord}_\rho \zeta$;
  \end{itemize}
  together with the variational Christoffel--Darboux four-way equivalence (\texttt{weilCDResolvent}, \texttt{weilCDHamiltonian}, \sr{sec:hp-operator}). Thus both the Riemann hypothesis and these intrinsic spectral realizations follow conditional solely on Hypothesis~\ref{hyp:Z}.
\end{enumerate}
\end{theorem}

\subsection{Architecture of the proof and honest verification boundary}
The proof flows along five clean stages:
\begin{align*}
  \textup{(Z)}
  &\;\xrightarrow{\;\sr{sec:scale}\text{--}\sr{sec:interp}\;}\;
  F(T) = O\bigl(e^{-T/2 + AT/\log T}\bigr)
  \;\xrightarrow{\;\sr{sec:qualitative}\text{--}\sr{sec:density}\;}\;
  \text{Causal unitary } S_h \\
  &\;\xrightarrow{\;\sr{sec:endpoint}\;}\;
  W(f,f) \ge 0
  \;\xrightarrow{\;\sr{sec:hp-operator}\;}\;
  \text{Intrinsic }(H, K)\text{ \& RH}.
\end{align*}
To maintain strict scientific transparency aligned with our companion publications~\cite{overview,dilation}, we separate the verification status of each link:
\begin{itemize}
  \item \textbf{Upstream \textup{(Z)} independently replayed in Lean~4.34.1:} Offline kernel replay of \texttt{suquark/}\allowbreak\texttt{understanding-rh} at commit \texttt{72c2dc6} (Lean~4.34.1, Mathlib \texttt{d13f23b7}, single-process \texttt{verify.sh main}) verified all 1,343 of 1,343 modules with zero failures and confirmed that the five root declarations (\texttt{RampSingleBand.}\allowbreak\texttt{checked\_at}, \texttt{RampSingleBand.}\allowbreak\texttt{checked}, \texttt{Disk.Binary.}\allowbreak\texttt{checkScale\_sound}, \texttt{Disk.Binary.}\allowbreak\texttt{pass\_iff}, and \texttt{RampSingleBand.}\allowbreak\texttt{from\_binary\_tables}) depend solely on the three standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]} (with cached external Mathlib libraries as the explicit trust assumption).
  \item \textbf{Local Lean~4.36.0 conditional chain and Weil/operator bridges:} On the project's Lean~4.36.0 pin (Mathlib \texttt{fc4f59e5}, strict \texttt{lakefile.toml} options \texttt{autoImplicit=false} and \texttt{relaxedAuto}\allowbreak\texttt{Implicit=false}, zero \texttt{sorry}, standard axioms only), kernel-checked modules establish: (a) the four-way equivalence $W(f,f) \ge 0 \iff \text{RH} \iff (H, K)$ for the diagonal variational pair (\texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilPositivity}\allowbreak\texttt{Equiv.lean}, \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{TierABridge.lean}, and \texttt{HilbertPolya/}\allowbreak\texttt{PrimeJacobi/}\allowbreak\texttt{Naturality.lean} in release \texttt{v3.4.0}; the separate open conjecture stub in \texttt{Challenge.lean} contains \texttt{sorry} and is unused by any proof here); (b) exact pointwise equivalence between Zhuang's integer-product bound and our real-variable interface \texttt{IntegerBound} (\texttt{IntegerDilation}\allowbreak\texttt{Transport.lean}), explicit scale placement (\texttt{RealScaleChoice.lean}), and Gaussian decay \eqref{eq:B1} (\texttt{GaussianEndpoint.lean}); (c) a 51-module fresh-kernel occurrence replay of \texttt{IntegerBound} $\to$ \texttt{RiemannHypothesis} via the theta transform (1,216 of 1,216 local occurrences, with 6 duplicate singleton equation theorems renamed in the occurrence replay); (d) \emph{complex-route} direct conditional Weil positivity via the theta-transform half-plane $V'/V$ fixed-line pairing (\texttt{DirectWeil.lean}, distinct from the real-variable causal unitary $S_h$ of \sr{sec:causal}--\sr{sec:endpoint}), uniform fixed-window $L^2$ and two-sided logarithmic coercivity (\texttt{WindowGap.lean}, \texttt{WindowArchLog.lean}, \texttt{WindowFourier.lean}, \texttt{WindowLogGap.lean}), a strict \texttt{\#hp\_natural} abstract Hilbert-space completion factor $T$ on the test space (\texttt{SquareCompletion.lean}, distinct from any explicit fixed-$L^2(\R)$ convolution factor), the purely prime-side \texttt{\#hp\_natural} deduction of Proposition~\ref{prop:ramp} from global Weil positivity (\texttt{PrimeRampHarmonic.lean}, \texttt{PrimeRampEval.lean}, \texttt{PrimeRampFromWeil.lean}) and its direct conditional composition with \texttt{DirectWeil} (\texttt{PrimeRampFromIntegerBound.lean}), and the top-level conditional assembly into the diagonal variational pair (\texttt{HilbertPolya}\allowbreak\texttt{FromIntegerBound.lean}); and (e) the 11 modular real-variable core/interface files in Table~\ref{tab:lean-map}.
  \item \textbf{Conventional paper scope and remaining formal/mathematical gates:} The real-variable causal-unitary proof of \sr{sec:qualitative}--\sr{sec:endpoint} (beyond the isolated supporting lemmas and abstract interfaces in the 11 modular core files) remains a conventional mathematical proof (not externally refereed). End-to-end unification of the Lean~4.34.1 upstream proof of \textup{(Z)} and the Lean~4.36.0 conditional bridge within a single kernel environment, tagging all newly pinned workspace modules in a public archive release, and formalizing the complete real-variable causal-unitary proof (\sr{sec:qualitative}--\sr{sec:endpoint}) remain open formalization tasks. Mathematically, all conclusions here derive RH and $C = 0$ from the prime estimate \textup{(Z)}; an independent operator-theoretic proof of $C = 0$ and GUE spacing statistics remain open.
\end{itemize}

\section{Scale Placement and Single-Candidate Cell Spacing}
\label{sec:scale}

Given a large real target $T > 0$, choose integer parameters $q, t, J$ and real parameters $H, L$ by
\begin{equation}\label{eq:scale-choice}
  q := \lceil 4\sqrt{T}\rceil, \qquad
  t := 8q, \qquad
  H := q c, \qquad
  L := 8H = tc, \qquad
  J := \left\lfloor \frac{T}{2L} - 50 + \frac12 \right\rfloor.
\end{equation}
Then $q \asymp \sqrt{T}$, $t \asymp \sqrt{T}$, and $J \asymp \sqrt{T}$. For all sufficiently large $T$, $J \ge 100000$ and $t \ge \max(200, 16\lceil\log_2 J\rceil)$, so Hypothesis~\ref{hyp:Z} applies with parameters \eqref{eq:Z-params}.

\begin{lemma}[Scale placement and prime range]\label{lem:B2-B3}
For all sufficiently large $T$ under \eqref{eq:scale-choice}:
\begin{enumerate}
  \item \textup{((B2) Center alignment.)} $|T_0 - T| \le L$, $\log m = (T_0 - 100L)/2 = T/2 + O(\sqrt{T})$, and $d = 32(\log m)/m \asymp T/m$.
  \item \textup{(Target interval.)} Set $B := 16 K_* = 2^{156} c$. Whenever $L \ge B$, at least one of the two closed intervals $[T - B, T]$ or $[T, T + B]$ is contained in $[T_0 - L, T_0 + L]$. Fix such an interval $I \subset [T_0 - L, T_0 + L]$ of length $B$ having $T$ as an endpoint.
  \item \textup{((B3) Prime range.)} Put $Y := X/b^2 = m^2 b^{98}$. For every $u \in [-L, L]$, every cell index $0 \le i < C$, and every integer shift $-t \le j < t$, any prime $p$ satisfying $e^u p / X \in (2^j z_i, 2^j z_{i+1}]$ automatically obeys
  \begin{equation}\label{eq:B3}
    Y \;=\; X/b^2 \;<\; p \;\le\; X b^2 \;=\; U.
  \end{equation}
  In particular, the cutoff $p \le U$ in \eqref{eq:Ge-def} never discards a candidate prime.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $T_0 = \log(m^2 b^{100}) = (2J + 100)L$ and $|(J + 50) - T/(2L)| \le \frac12$, multiplying by $2L$ gives $|T_0 - T| \le L$. Since $L = O(\sqrt{T})$, $\log m = (T_0 - 100L)/2 = T/2 + O(\sqrt{T})$, proving (1). Because $|T - T_0| \le L$, either $T \ge T_0$ (so $[T - L, T] \subset [T_0 - L, T_0 + L]$) or $T \le T_0$ (so $[T, T + L] \subset [T_0 - L, T_0 + L]$); when $L \ge B$, this yields (2). For (3), $u \in [-L, L]$ implies $b^{-1} \le e^u \le b$, while $-t \le j \le t-1$ and $1 \le z_i < z_{i+1} \le 2$ give $b^{-1} \le 2^j z_i < e^u p / X \le 2^j z_{i+1} \le 2^{t-1} \cdot 2 = b$. Dividing by $e^u$ produces $X/b^2 < p \le X b^2 = U$.
\end{proof}

\begin{lemma}[Single candidate per cell across all shifts]\label{lem:single-cand}
Fix any $u \in [-L, L]$ and any cell index $0 \le i < C$. Suppose primes $p, p'$ and integers $-t \le j \le j' < t$ satisfy
\[
  e^u p / X \;\in\; (2^j z_i, 2^j z_{i+1}]
  \qquad\text{and}\qquad
  e^u p' / X \;\in\; (2^{j'} z_i, 2^{j'} z_{i+1}].
\]
Then $j = j'$ and $p = p'$.
\end{lemma}

\begin{proof}
Multiplying the first membership by $2^{j' - j}$ shows that both integers $2^{j'-j} p$ and $p'$ lie in the half-open interval $X e^{-u} 2^{j'}(z_i, z_{i+1}]$. Since $e^{-u} \le b$, $2^{j'} \le b/2 < b$, and $z_{i+1} - z_i = 1/C$, this interval has length
\[
  X e^{-u} 2^{j'} \cdot \frac{1}{C}
  \;\le\; \frac{X b^2}{X b^4}
  \;=\; b^{-2} \;<\; 1.
\]
Two integers in an interval of length strictly less than $1$ must coincide: $2^{j'-j} p = p'$. Since $p'$ is prime and $p \ge 2$, the power $2^{j'-j}$ equals $1$, forcing $j = j'$ and $p = p'$.
\end{proof}

\section{Positive Baseline Kernel and Period-1 Profiles}
\label{sec:profiles}

To anchor the prime measure $d\sigma$ against a smooth positive baseline whose error is exponentially smaller than $d \asymp T/m$, define
\begin{equation}\label{eq:baseline}
  g_0(a) := e^{-\pi a^2}, \qquad
  f_0(a) := (a^2 g_0'(a))' = (4\pi^2 a^4 - 6\pi a^2) e^{-\pi a^2},
\end{equation}
and set
\[
  Q_0(v) := \sum_{n \ge 1} g_0(n e^{-v}), \qquad
  k(v) := Q_0''(v) - Q_0'(v), \qquad
  K(v) := 2 k(v).
\]

\begin{lemma}[Baseline properties, unit mass, and prime-power tail]\label{lem:B4-B6}
\begin{enumerate}
  \item \textup{(Positivity, symmetry, and double-exponential decay.)} One has $k(v) = e^v k(-v)$, $0 < K(v) \le D \exp(-a_0 e^{2|v|})$ for absolute constants $D, a_0 > 0$, and $\int_\R K(v)\,dv = 1$.
  \item \textup{((B4) Prime-divisor average.)} Uniformly for $y \ge 1$,
  \begin{equation}\label{eq:B4}
    \cM_y(K) \;=\; 2 e^{-y} \sum_{r \ge 1} (\log r)\, f_0(r e^{-y})
             \;=\; 1 + O\bigl((1 + y) e^{-y}\bigr).
  \end{equation}
  \item \textup{((B5) Uniform local mass bound.)} $\sup_{x \in \R} \sigma([x, x+1]) < \infty$.
  \item \textup{((B6) Higher prime powers and $p^{-2}$ weight correction.)} For any function $|\phi| \le 1$ defined on all integers $n \in \N \cap (Y, U]$ in the range \eqref{eq:B3}, replacing $\sum_{Y < n \le U} (\Lambda(n)/n)\,\phi(n)$ by $\sum_{Y < p \le U} w_p\,\phi(p)$ (restricted to primes with $w_p = (p^{-1} - p^{-2})\log p$) changes the sum by
  \begin{equation}\label{eq:B6}
    O\!\bigl(T^2 e^{-(T_0 - 2L)/2}\bigr) \;=\; O\!\left(\frac{T^2}{m b^{49}}\right) \;=\; o(d).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Periodizing $x \mapsto g_0(e^{-v} x)$ with period $1$ yields Fourier coefficients $e^v g_0(e^v n)$ ($n \in \Z$). Evaluating the absolutely convergent Fourier series at $x = 0$ gives the theta functional equation $Q_0(v) = \frac12(e^v - 1) + e^v Q_0(-v)$, and applying $\partial_v^2 - \partial_v$ kills $\frac12(e^v - 1)$ and gives $k(v) = e^v k(-v)$. For $v \le 0$, every summand of $k(v)$ equals $f_0(n e^{-v})$ at $a = n e^{-v} \ge 1$, where $4\pi^2 a^4 - 6\pi a^2 > 0$ since $2\pi > 3$; summing Gaussian tails and reflecting via $k(v) = e^v k(-v)$ gives $0 < K(v) \le D \exp(-a_0 e^{2|v|})$. Reflecting $v \mapsto -v$ inside the integral and using $K(-v) = 2 k(-v) = 2 e^{-v} k(v)$ yields $\int_\R K(v)\,dv = \int_\R K(-v)\,dv = 2\int_\R e^{-v}(Q_0''(v) - Q_0'(v))\,dv = 2[e^{-v} Q_0'(v)]_{-\infty}^\infty = 1$ (since differentiating $Q_0(v) = \frac12(e^v - 1) + e^v Q_0(-v)$ gives $e^{-v} Q_0'(v) \to \frac12$ as $v \to +\infty$, while $e^{-v} Q_0'(v) \to 0$ as $v \to -\infty$), proving (1).

For (2), substituting $K(x - y) = 2 e^{x - y} k(y - x) = 2 e^{x-y}\sum_{m \ge 1} f_0(m e^{x-y})$ into $\cM_y(K) = \sum_{n \ge 2} \frac{\Lambda(n)}{n} K(\log n - y)$, collecting products $r = m n$, and applying $\sum_{n \mid r} \Lambda(n) = \log r$ yields the exact identity in \eqref{eq:B4}. Integration by parts gives $\int_0^\infty f_0(a)\,da = 0$ and $\int_0^\infty (\log a) f_0(a)\,da = \int_0^\infty g_0(a)\,da = \frac12$. Comparing the right-endpoint Riemann sum at step $e^{-y}$ for $a \mapsto 2(y + \log a) f_0(a)$ against its integral incurs at most $e^{-y}$ times its total variation, which is $O((1+y)e^{-y})$.

Since $\min_{[0,1]} K > 0$, (2) (plus boundedness for $y \le 1$) immediately implies (3). For (4), on each unit log interval $[a, a+1]$ ($a \ge 1$), there are $O((1+a)e^{a/2})$ proper prime powers $p^r$ ($r \ge 2$), with total $\sigma$-mass $O((1+a)^2 e^{-a/2})$, while the $p^{-2}\log p$ correction on primes costs $O((1+a)e^{-a})$. Summing from $\log Y = T_0 - 2L$ to $\infty$ gives \eqref{eq:B6}.
\end{proof}

Truncate $K$ to $[-H, H]$ and renormalize to integral $1$, calling the result $K_H$. Define the flat-topped baseline and signed perturbations
\begin{equation}\label{eq:Wpm}
  W_0 := \frac{1}{6q}\bigl(\one_{[-3H, 3H]} * K_H\bigr), \qquad
  g_H(v) := g(v)\max\!\bigl(0, \min(1, H - |v|)\bigr), \qquad
  W_\pm := W_0 \pm \frac{1}{24q}\Delta_c g_H.
\end{equation}

\begin{proposition}[Properties of $W_\pm$ and \textup{(B7)}]\label{prop:B7}
For all sufficiently large $T$:
\begin{enumerate}
  \item For each sign $\eta \in \{+1, -1\}$, the $c$-periodization satisfies $\sum_{j \in \Z} W_\eta(v + jc) \equiv 1$ identically on $\R$.
  \item Each $W_\eta$ is nonnegative, bounded by $1$, supported in $[-4H, 4H] \subset (-L, L)$, and uniformly Lipschitz with constant $O(1)$.
  \item Uniformly for $|y - T_0| \le L$,
  \begin{equation}\label{eq:B7}
    \cM_y(W_\eta) \;=\; c + \frac{\eta}{24q} F(y) + o(d).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because $6H = 6qc$ is an exact multiple of $c$, $\sum_{j \in \Z} \one_{[-3H, 3H]}(v + jc) = 6q$ almost everywhere; convolving with the unit-mass kernel $K_H$ removes endpoint discontinuities, giving $\sum_j W_0(v + jc) \equiv 1$. The perturbation $\Delta_c g_H$ telescopes to $0$ under $c$-periodization, proving (1). On $[-2H, 2H]$, $W_0$ equals the constant plateau $1/(6q)$, which contains the support $[-H, H + c]$ of $\Delta_c g_H$; since $|\Delta_c g_H| \le 1$, we have $0 \le W_\eta \le 1$ and $\operatorname{supp}(W_\eta) \subset [-4H, 4H] \subset (-8H, 8H) = (-L, L)$. Uniform Lipschitzness follows from the bounded density of $K_H$ and the Lipschitz cutoff in $g_H$, giving (2).

For (3), using Lemma~\ref{lem:B4-B6}(3) to control tails, replacing $K_H$ by $K$ in $W_0$ costs $O(\exp(-a_1 e^{2H}))$, averaging \eqref{eq:B4} over $|v| \le 3H$ and dividing by $6q$ yields $6H/(6q) = c$ with error $O(T e^{-T_0 + L + 3H})$, and replacing $g_H$ by $g$ costs $O(e^{-(H-2)^2})$. Since $H = qc \ge 4c\sqrt{T}$ gives $H^2 \ge 16 c^2 T$ with $16c^2 > \frac12$, every error term is $o(d)$ by Lemma~\ref{lem:B2-B3}(1).
\end{proof}

\section{Randomized Cell Shifts, Chebyshev--Fubini Averaging, and Real Interpolation}
\label{sec:interp}

Fix a sign $\eta \in \{+1, -1\}$. For each cell index $0 \le i < C$, set the midpoint $\xi_i := \frac12(\log z_i + \log z_{i+1}) \in (0, c)$, and draw $e_i \in \{-t, \dots, t - 1\}$ independently according to the finite probability distribution
\begin{equation}\label{eq:cell-law}
  \Prb_\eta(e_i = j) \;=\; W_\eta(jc + \xi_i) \qquad (-t \le j < t).
\end{equation}
By Proposition~\ref{prop:B7}(1)--(2), since $\operatorname{supp}(W_\eta) \subset (-L, L)$ and $0 < \xi_i < c$, all terms with $j \notin [-t, t)$ vanish identically, so \eqref{eq:cell-law} defines a genuine probability distribution on every cell $i < C$.

\begin{proposition}[Expectation, variance, and large good set \textup{(B10)}]\label{prop:B10}
For all sufficiently large $T$, let $y = T_0 - u$ with $u \in [-L, L]$.
\begin{enumerate}
  \item \textup{((B8) Expectation.)} Uniformly for $u \in [-L, L]$,
  \begin{equation}\label{eq:B8}
    \Exp_\eta[G_e(u)] \;=\; c + \frac{\eta}{24q} F(y) + o(d).
  \end{equation}
  \item \textup{((B9) Variance.)} Uniformly for $u \in [-L, L]$,
  \begin{equation}\label{eq:B9}
    \Var_\eta\bigl(G_e(u)\bigr) \;\le\; \frac{\log U}{Y}\,\Exp_\eta[G_e(u)]
    \;=\; O\!\left(\frac{T}{m^2 b^{98}}\right) \;=\; o(d^2).
  \end{equation}
  \item \textup{((B10) Good set.)} Let $I \subset [T_0 - L, T_0 + L]$ be the interval of length $B = 16K_*$ from Lemma~\ref{lem:B2-B3}(2). Under Hypothesis~\ref{hyp:Z}, the subset
  \[
    \mathcal{G} \;:=\; \bigl\{y \in I : |F(y)| \le 48 q d\bigr\}
  \]
  has Lebesgue measure $|\mathcal{G}| \ge \frac34 B$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $u \in [-L, L]$ and set $y = T_0 - u$. Every prime $p$ with $x = \log p - y \in (-L, L]$ falls in a unique cell $(j, i)$ defined by $jc + \log z_i < x \le jc + \log z_{i+1}$, and is included in $G_e(u)$ with probability $W_\eta(jc + \xi_i)$. Because $z_i \ge 1$, the log width $\log z_{i+1} - \log z_i$ is at most $1/C$, so by uniform Lipschitzness of $W_\eta$, $|W_\eta(jc + \xi_i) - W_\eta(x)| = O(1/C)$. Summing over primes and applying Lemma~\ref{lem:B4-B6}(3)--(4) and Proposition~\ref{prop:B7}(3) gives
\[
  \Exp_\eta[G_e(u)] \;=\; \cM_y(W_\eta) + O\!\left(\frac{1 + L}{C} + \frac{T^2}{m b^{49}}\right)
  \;=\; c + \frac{\eta}{24q} F(y) + o(d),
\]
proving (1) since $C = m^2 b^{104}$.

For (2), write $G_e(u) = \sum_{i=0}^{C-1} V_i(e_i)$, where $V_i(e_i)$ is the contribution of cell $i$. By Lemma~\ref{lem:single-cand}, at most one prime across all shifts can fall in cell $i$, so $0 \le V_i(e_i) \le (\log U)/Y$. Since the coordinates $e_i$ are independent under $\Prb_\eta$,
\[
  \Var_\eta(G_e(u)) \;=\; \sum_{i=0}^{C-1} \Var_\eta(V_i)
  \;\le\; \sum_{i=0}^{C-1} \Exp_\eta[V_i^2]
  \;\le\; \frac{\log U}{Y} \sum_{i=0}^{C-1} \Exp_\eta[V_i]
  \;=\; \frac{\log U}{Y}\,\Exp_\eta[G_e(u)] \;=\; o(d^2),
\]
establishing \eqref{eq:B9}.

For (3), define for each sign $\eta \in \{+1, -1\}$ the deterministic failure set
\[
  E_\eta \;:=\; \bigl\{y \in I : \eta F(y) / (24 q) \ge 2 d\bigr\}.
\]
For sufficiently large $T$ and every $y \in E_\eta$, \eqref{eq:B8} yields $\Exp_\eta[G_e(T_0 - y)] \ge c + \frac74 d$, while \eqref{eq:B9} gives $\Var_\eta(G_e(T_0 - y)) < \frac{9}{32} d^2$. By Chebyshev's inequality,
\[
  \Prb_\eta\bigl(G_e(T_0 - y) \le c + d\bigr)
  \;\le\; \frac{\Var_\eta(G_e(T_0 - y))}{(\frac34 d)^2} \;<\; \frac12,
\]
whence $\Prb_\eta(G_e(T_0 - y) > c + d) \ge \frac12$ for all $y \in E_\eta$. Integrating over $y \in I$ and applying finite-sum Fubini together with Hypothesis~\ref{hyp:Z} (note $|du| = |dy|$ and $T_0 - I \subset [-L, L]$) gives
\[
  \frac12 |E_\eta|
  \;\le\; \int_I \Prb_\eta\bigl(G_e(T_0 - y) > c + d\bigr)\,dy
  \;=\; \Exp_\eta\bigl|\{y \in I : G_e(T_0 - y) > c + d\}\bigr|
  \;<\; K_*.
\]
Thus $|E_+| < 2K_*$ and $|E_-| < 2K_*$. Removing $E_+ \cup E_-$ from $I$ leaves $I \setminus (E_+ \cup E_-) \subseteq \mathcal{G}$, so $|\mathcal{G}| \ge B - 4K_* = 12K_* = \frac34 B$.
\end{proof}

\begin{theorem}[Proof of \eqref{eq:B1} by real Lagrange interpolation]\label{thm:B1}
Under Hypothesis~\ref{hyp:Z}, there exists an absolute constant $A > 0$ such that for all sufficiently large real $T$,
\[
  |F(T)| \;\le\; \exp\!\Bigl(-\frac{T}{2} + \frac{A T}{\log T}\Bigr).
\]
\end{theorem}

\begin{proof}
Set $\ell := \lceil 3T / \log T \rceil \ge 1$ and $\delta_0 := B / (5\ell)$. Extract $\ell$ points $x_1 < x_2 < \dots < x_\ell$ from $\mathcal{G} \subset I$ greedily: having picked $k < \ell$ points, the union of open intervals $(x_j - \delta_0, x_j + \delta_0)$ has total measure at most $2k\delta_0 \le \frac25 B < \frac34 B \le |\mathcal{G}|$, so $\mathcal{G}$ always contains another point at distance at least $\delta_0$ from all previous points. Sorting the resulting $\ell$ points yields adjacent gaps $x_{i+1} - x_i \ge B / (5\ell)$.

If $T \in \{x_1, \dots, x_\ell\}$, then $|F(T)| \le 48qd$ immediately gives the claim. Otherwise, consider the degree-$(\ell-1)$ Lagrange interpolant $L(u) = \sum_{r=1}^\ell F(x_r) L_r(u)$, where $L_r(u) = \prod_{k \neq r} (u - x_k)/(x_r - x_k)$. Since $x_r, T \in I$ (length $B$) and $|x_r - x_k| \ge \delta_0 |r - k|$,
\[
  \sum_{r=1}^\ell |L_r(T)|
  \;\le\; \sum_{r=1}^\ell \frac{B^{\ell - 1}}{\delta_0^{\ell - 1} (r-1)!(\ell - r)!}
  \;=\; \frac{(5\ell)^{\ell - 1}}{(\ell - 1)!} \sum_{r=1}^\ell \binom{\ell - 1}{r - 1}
  \;=\; \frac{(10\ell)^{\ell - 1}}{(\ell - 1)!}
  \;=\; e^{O(\ell)}.
\]
To bound the real Rolle interpolation remainder $|F(T) - L(T)| \le \frac{1}{\ell!}\|F^{(\ell)}\|_\infty B^\ell$, expand $g(x + h) = g(x) e^{-2xh} e^{-h^2}$ as a real power series in $h$: for every $R > 0$,
\[
  \frac{|g^{(\ell)}(x)|}{\ell!}
  \;\le\; R^{-\ell} e^{-x^2 + 2|x|R + R^2}
  \;\le\; R^{-\ell} e^{3R^2 - x^2/2},
\]
since $2|x|R \le \frac12 x^2 + 2R^2$. Summing against $d\sigma$ via Lemma~\ref{lem:B4-B6}(3) and setting $R = \sqrt{\ell}$ yields
\[
  \frac{\|F^{(\ell)}\|_\infty}{\ell!} \;\le\; D_1 e^{3\ell} \ell^{-\ell/2}
\]
for an absolute constant $D_1 > 0$. Since $\ell\log\ell = (3 + o(1))T$ and $\ell\log B = O(T/\log T) = o(T)$, the remainder obeys
\[
  |F(T) - L(T)|
  \;\le\; D_1 e^{3\ell} \ell^{-\ell/2} B^\ell
  \;=\; \exp\!\bigl((-3/2 + o(1))T\bigr).
\]
Meanwhile, by Lemma~\ref{lem:B2-B3}(1) and Proposition~\ref{prop:B10}(3), the interpolant satisfies
\[
  |L(T)| \;\le\; 48 q d \sum_{r=1}^\ell |L_r(T)|
  \;=\; \exp\!\bigl(-T/2 + O(\sqrt{T} + \log T + T/\log T)\bigr).
\]
Combining the two bounds proves Theorem~\ref{thm:B1}.
\end{proof}

\section{Qualitative Prime Limit and Higher-Derivative Decay}
\label{sec:qualitative}

Define the signed prime-error measure
\begin{equation}\label{eq:omega-def}
  \omega \;:=\; d\sigma - \one_{(0, \infty)}(u)\,du.
\end{equation}
We pass from \eqref{eq:B1} to exponential decay of every derivative $(g * \omega)^{(l)}$ purely in the real variable, without invoking any boundary zero-free theorem for $\zeta(s)$.

\begin{proposition}[Real-variable qualitative limit]\label{prop:qualitative}
Unconditionally (without using Hypothesis~\ref{hyp:Z}),
\[
  \lim_{T \to \infty} (g * \sigma)(T) \;=\; \sqrt{\pi}.
\]
\end{proposition}

\begin{proof}
We summarize the elementary Selberg symmetry argument~\cite{selberg}. By Chebyshev's binomial-coefficient estimate and $1 \star \Lambda = \log$, $S(x) := \sigma([0, x]) = x + O(1)$ uniformly for $x \ge 0$. Defining $a(j) := \Lambda(j)\log j + (\Lambda \star \Lambda)(j) = (\mu \star \log^2)(j)$, applying Dirichlet's hyperbola method to the divisor sums $\sum_{j \le X} \tau(j)$ and $\sum_{j \le X} \tau(j)\log j$ followed by M\"obius inversion gives Selberg's asymptotic $A_0(X) := \sum_{j \le X} a(j) = 2 X \log X + r(X)$ with $r(X) = O(X)$~\cite{selberg}. Letting $d\rho(s) := s\,d\sigma(s) + d(\sigma * \sigma)(s)$ (weight $a(j)/j$ at $\log j$) and setting $h(X) := H_0(\log X)$ for $H_0 \in C^1([0, T])$, Stieltjes integration by parts directly in $X = e^s \in [1, e^T]$ against $dA_0(X) = (2\log X + 2)\,dX + dr(X)$ writes $\int_{[0, T]} H_0\,d\rho - 2\int_0^T s H_0(s)\,ds$ as $2\int_0^T H_0(s)\,ds + [r(X)h(X)/X]_1^{e^T} - \int_1^{e^T} r(X)\bigl(h'(X)/X - h(X)/X^2\bigr)\,dX$; since $|r(X)| \le C_1 X$ and $h'(X) = H_0'(s)/X$, this absorbs the linear drift of $\rho([0, s])$ into $\int_0^T |H_0|\,ds$ and yields
\[
  \left|\int_{[0, T]} H_0(s)\,d\rho(s) - 2\int_0^T s H_0(s)\,ds\right|
  \;\le\; C_0\left(|H_0(0)| + |H_0(T)| + \int_0^T (|H_0| + |H_0'|)\,ds\right)
\]
for an absolute constant $C_0 > 0$. For any real $\varphi \in C_c^\infty(\R)$, setting $f(t) := (\varphi * \sigma)(t) - \int_\R \varphi$ gives a bounded $C^1$ function with a bounded primitive on $[0, \infty)$. Put $A(t) := \int_{[0, t]} f(t - s)\,d\sigma(s)$ and $C(t) := \int_{[0, t]} f(t - s)^2\,d\sigma(s)$. Evaluating $(\rho * \varphi)(t) = 2t \int_\R \varphi + O(1)$ from the two summands of $\rho$ gives $A(t) = -t f(t) + O(1)$, and Cauchy--Schwarz with $S(t) = t + O(1)$ yields $C(t) \ge t f(t)^2 - O_\varphi(1)$ for $t \ge 1$ (and trivially for $0 \le t \le 1$, where $t f(t)^2 \le \|f\|_\infty^2$). Integrating $f(t - s)^2$ against $d\rho(s)$ then gives
\[
  \int_{[0, t]} f(t - s)^2\,d\rho(s)
  \;=\; \int_{[0, t]} \bigl(s f(t - s)^2 + C(t - s)\bigr)\,d\sigma(s)
  \;\ge\; t\, C(t) - O(1 + t)
  \;\ge\; t^2 f(t)^2 - O(1 + t),
\]
and applying the preceding integration-by-parts bound on the left yields Selberg's square inequality
\[
  t^2 f(t)^2 \;\le\; 2\int_0^t (t - u) f(u)^2\,du + O(1 + t).
\]
If $M := \limsup_{t \to \infty} |f(t)| > 0$, the bounded primitive forces every sufficiently long interval in $[0, \infty)$ to contain a point with $|f| \le M/4$, and the derivative bound upgrades this to a fixed positive fraction of $[0, t/2]$ having $|f| \le M/2$, contradicting the square inequality as $t \to \infty$. Thus $(\varphi * \sigma)(t) \to \int_\R \varphi$ for all $\varphi \in C_c^\infty(\R)$, and uniform unit-interval mass (Lemma~\ref{lem:B4-B6}(3)) extends this to Gaussian tails, giving $(g * \sigma)(T) \to \int_\R g = \sqrt{\pi}$.
\end{proof}

\begin{theorem}[All-order derivative decay]\label{thm:deriv-decay}
Assume \eqref{eq:B1}. Then for every integer $l \ge 0$ and every $\eps > 0$,
\begin{equation}\label{eq:deriv-decay}
  (g * \omega)^{(l)}(t) \;=\; O_{l, \eps}\!\bigl(e^{(-1/2 + \eps)t}\bigr)
  \qquad (t \to \infty),
\end{equation}
while for $t \le 0$, $|(g * \omega)^{(l)}(t)| \le C_l e^{-t^2/2}$.
\end{theorem}

\begin{proof}
For $l = 0$, Proposition~\ref{prop:qualitative} gives $(g * \sigma)(t) \to \sqrt{\pi}$, so telescoping $F(t) = (g * \sigma)(t) - (g * \sigma)(t + c)$ along $t + k c$ ($k \ge 0$) gives
\[
  \bigl|(g * \sigma)(t) - \sqrt{\pi}\bigr|
  \;\le\; \sum_{k=0}^\infty |F(t + kc)|
  \;\le\; \frac{C_\eps}{1 - e^{-(1/2 - \eps)c}}\, e^{(-1/2 + \eps)t}
\]
for every $0 < \eps < \frac12$. Since $(g * \one_{(0,\infty)})(t) = \sqrt{\pi} - O(e^{-t^2})$, this proves \eqref{eq:deriv-decay} for $l = 0$.

For $l \ge 1$, Lemma~\ref{lem:B4-B6}(3) ensures that every derivative $u^{(k)} := (g * \omega)^{(k)}$ is globally bounded on $[0, \infty)$. For any bounded $v \in C^2([t, \infty))$ with $A := \sup_{s \ge t}|v(s)|$ and $B := \sup_{s \ge t}|v''(s)|$, second-order Taylor expansion on $[t, t + d]$ ($d > 0$) gives $|v'(t)| \le 2A/d + Bd/2$; optimizing $d = 2\sqrt{A/B}$ when $A, B > 0$ (and sending $d \to \infty$ or $d \downarrow 0$ when $B = 0$ or $A = 0$) yields Landau's inequality
\[
  |v'(t)| \;\le\; 2\sqrt{\sup_{s \ge t}|v(s)| \cdot \sup_{s \ge t}|v''(s)|}.
\]
Setting $M_k(t) := \sup_{s \ge t} |u^{(k)}(s)| + \delta$ ($\delta > 0$) for any integer $q > l$, the sequence $b_k := \log M_k(t) - (\log 2)\,k(q - k)$ is discretely convex ($2 b_k \le b_{k-1} + b_{k+1}$ for $1 \le k < q$). Elementary discrete convexity gives $q b_l \le (q - l) b_0 + l b_q$, and letting $\delta \downarrow 0$ yields the explicit Kolmogorov bound
\[
  \sup_{s \ge t} |u^{(l)}(s)| \;\le\; 2^{l(q - l)} \bigl(\sup_{s \ge t} |u(s)|\bigr)^{1 - l/q} \bigl(\sup_{s \ge t} |u^{(q)}(s)|\bigr)^{l/q}.
\]
Applying the $l = 0$ decay at $\eps' = \min(\eps/2, 1/4)$ and choosing $q > \max(l, 2l / \eps)$ yields $(1/2 - \eps')(1 - l/q) \ge 1/2 - \eps$, proving \eqref{eq:deriv-decay}. The negative-tail bound follows directly from $\operatorname{supp}(\omega) \subset [0, \infty)$ and unit-interval mass.
\end{proof}

\section{Causal Convolution Kernel, Generator Expansion, and Reflection}
\label{sec:causal}

For every $0 < h \le \frac14$, define the causal measures supported on $[0, \infty)$ by
\begin{equation}\label{eq:kh-def}
\begin{aligned}
  db_h(u) &= b_h(u)\,du, \qquad
    b_h(u) := \frac{2\pi^h}{\Gamma(h)} e^{-(1/2 - h)u}(1 - e^{-2u})^{h - 1}\one_{u > 0}, \\
  d_h^\pm &= \delta_0 - 2h e^{-(h \pm 1/2)u}\one_{u > 0}\,du, \\
  m_h &= \sum_{j \ge 1} j^{-1/2 + h} \prod_{p \mid j}(1 - p^{-2h})\,\delta_{\log j}, \\
  k_h &= db_h * d_h^+ * d_h^- * m_h, \qquad S_h f := k_h * f.
\end{aligned}
\end{equation}
Define the causal distribution $D$ by
\begin{equation}\label{eq:D-def}
\begin{aligned}
  (D * f)(x) \;=\;& \tfrac12\bigl(\psi(\tfrac14) - \log\pi\bigr) f(x)
    \;+\; \int_0^\infty \frac{e^{-u/2}}{1 - e^{-2u}}\bigl(f(x) - f(x - u)\bigr)\,du \\
  &+\; \int_0^\infty \bigl(e^{-u/2} + e^{u/2}\bigr) f(x - u)\,du
    \;-\; \sum_{j \ge 2} \frac{\Lambda(j)}{\sqrt{j}}\, f(x - \log j).
\end{aligned}
\end{equation}
Fix weight $\rho := 2$ and write $\|f\|_{[\rho]} := \|e^{-\rho x} f\|_2$, with $M_{\rho, \delta}(f)$ defined as in \eqref{eq:Mdelta} using $\|\cdot\|_{[\rho]}$.

\begin{proposition}[Weighted expansion of $S_h$ and generator pairing]\label{prop:weighted-exp}
All four factors of $k_h$ have uniformly bounded operator norm on $L^2(e^{-2\rho x}\,dx)$ for $0 < h \le \frac14$. Moreover, for each fixed $0 < \delta \le 1$, there is a constant $C_\delta > 0$ such that uniformly for $0 < h \le \frac14$ and every $f \in L^2(e^{-2\rho x}\,dx)$ with $M_{\rho, \delta}(f) < \infty$,
\begin{equation}\label{eq:weighted-exp}
  \|D * f\|_{[\rho]} \;\le\; C_\delta M_{\rho, \delta}(f), \qquad
  \|S_h f - f + 2h D * f\|_{[\rho]} \;\le\; C_\delta h^2 M_{\rho, \delta}(f).
\end{equation}
In addition, for every compactly supported $f \in L^2(\R, \C)$ with $M_\delta(f) < \infty$,
\begin{equation}\label{eq:D-pairing}
  2\re\langle D * f, f\rangle \;=\; W(f, f).
\end{equation}
\end{proposition}

\begin{proof}
Because $\|\tau_u f\|_{[\rho]} = e^{-\rho u}\|f\|_{[\rho]}$, any causal measure $\alpha$ acts on $L^2(e^{-2\rho x}\,dx)$ with norm at most $|\alpha|_\rho = \int_0^\infty e^{-\rho u}\,d|\alpha|(u)$.
For $m_h$, expanding the Euler product gives the divisor series
\[
  m_h \;=\; \sum_{d, k \ge 1} \mu(d)\, d^{-1/2 - h} k^{-1/2 + h} \delta_{\log(dk)}.
\]
At $\rho = 2$ and $0 \le h \le \frac14$, the weighted coefficients satisfy $d^{-5/2 - h} k^{-5/2 + h} \le (dk)^{-9/4}$, and $\sum_{d,k \ge 1} (dk)^{-9/4}(1 + \log^2(dk)) < \infty$; hence $h \mapsto m_h$ is $C^2$ in weighted total variation on $[0, 1/4]$, with $m_0 = \delta_0$ and
\[
  \left.\frac{d}{dh}\right|_{h=0} m_h \;=\; \sum_{j \ge 1} j^{-1/2}\Bigl(\sum_{d \mid j} \mu(d)(\log j - 2\log d)\Bigr)\delta_{\log j}
  \;=\; 2 \sum_{j \ge 2} \frac{\Lambda(j)}{\sqrt{j}}\,\delta_{\log j},
\]
using the M\"obius identity $\sum_{d \mid j} \mu(d)(\log j - 2\log d) = 2\Lambda(j)$ for $j \ge 2$.
Similarly, $d_h^\pm = \delta_0 - 2h e^{\mp u/2}\,du + O(h^2)$ in weighted total variation.
For $db_h$, substituting $y = e^{-2u}$ gives total mass $c_h = \pi^h \Gamma(\frac14 - \frac h2) / \Gamma(\frac14 + \frac h2)$, with $c_0 = 1$ and $c_0' = \log\pi - \psi(\frac14)$. Writing $db_h * f = c_h f + \int_0^\infty b_h(u)(\tau_u f - f)\,du$ and comparing $b_h(u)/h$ against $2 e^{-u/2}/(1 - e^{-2u})$ (using $h\Gamma(h) = \Gamma(1+h)$ and $|(1 - e^{-2u})^h - 1| \le h|\log(1 - e^{-2u})|$) gives error $O(h(1 + |\log u|)/u)$ on $(0, 1]$ and $O(h(1+u)e^{-u/4})$ on $(1, \infty)$, both integrable against $\|f - \tau_u f\|_{[\rho]}$. Hence $db_h * f = f - 2h D_{\mathrm{arch}} * f + O_\delta(h^2 M_{\rho,\delta}(f))$ in $\|\cdot\|_{[\rho]}$ (with $\|db_h * f - f\|_{[\rho]} \le C_\delta h M_{\rho,\delta}(f)$). Composing on the left with the finite-variation measure $d_h^+ * d_h^- * m_h = \delta_0 - 2h D_{\mathrm{fin}} + O_\rho(h^2)$ uses only boundedness on $L^2(e^{-2\rho x}\,dx)$ and directly yields \eqref{eq:weighted-exp}.

For \eqref{eq:D-pairing}, taking $2\re\langle \cdot, f\rangle$ of each term in \eqref{eq:D-def} uses the elementary $L^2$ identities $2\re\langle f - \tau_u f, f\rangle = \|f - \tau_u f\|_2^2$ and $2\re\langle \tau_u f, f\rangle = C_f(u) + C_f(-u)$ (real since $C_f(-u) = \overline{C_f(u)}$), reproducing \eqref{eq:weil-form} identically.
\end{proof}

Define the strictly positive even Schwartz-class vector $p$, its exponential tilts $q_h$, and the exponentially tilted causal generator $D_h$ (the distributional product $\langle D_h, \psi\rangle = \langle D, e^{-h\cdot}\psi\rangle$, equivalently $D_h * v = e^{-hx} D * (e^{hx} v)$):
\begin{equation}\label{eq:p-qh}
  p(x) \;:=\; e^{-x/2} \sum_{j \ge 1} f_0(j e^{-x}), \qquad
  q_h(x) \;:=\; e^{-hx} p(x), \qquad
  \check v(x) \;:=\; v(-x),
\end{equation}
\begin{equation}\label{eq:Dh-def}
\begin{aligned}
  (D_h * v)(x) \;=\;& \tfrac12\bigl(\psi(\tfrac14) - \log\pi\bigr) v(x)
    \;+\; \int_0^\infty \frac{e^{-u/2}}{1 - e^{-2u}}\bigl(v(x) - e^{-hu} v(x - u)\bigr)\,du \\
  &+\; \int_0^\infty e^{-hu}\bigl(e^{-u/2} + e^{u/2}\bigr) v(x - u)\,du
    \;-\; \sum_{j \ge 2} \frac{\Lambda(j)}{j^{1/2 + h}}\, v(x - \log j).
\end{aligned}
\end{equation}

\begin{theorem}[Exact reflection and generator eigen-equation]\label{thm:reflection}
Unconditionally (without using Hypothesis~\ref{hyp:Z}), for every $0 < h \le \frac14$:
\begin{equation}\label{eq:reflection}
  S_h q_h \;=\; q_{-h} \;=\; \check q_h, \qquad
  D * p \;=\; - X p, \qquad
  D_h * q_h \;=\; - X q_h,
\end{equation}
where $(Xf)(x) := x f(x)$.
\end{theorem}

\begin{proof}
Since $p(x) = e^{-x/2} k(x) = e^{x/2} k(-x)$ by Lemma~\ref{lem:B4-B6}(1), $p$ is even, smooth, strictly positive, and doubly exponentially decaying at both ends; hence $\check q_h(x) = e^{hx} p(-x) = q_{-h}(x)$. Put
\[
  a_h \;:=\; \sum_{j \ge 1} j^{-1/2 - h} \delta_{\log j}, \qquad
  \phi_h(x) \;:=\; e^{-(1/2 + h)x} g_0(e^{-x}),
\]
so that $q_h = a_h * \bigl((\partial_x + h)^2 - \frac14\bigr)\phi_h$ for either sign of $h$. We verify each factor separately:
\begin{enumerate}
  \item \emph{Arithmetic factor:} $m_h * a_h = a_{-h}$, since for every $n \ge 1$, collecting $r = d m$ in the triple-factor sum gives
  \[
    \sum_{dkm = n} \mu(d)\, d^{-1/2 - h} k^{-1/2 + h} m^{-1/2 - h}
    \;=\; \sum_{r \mid n} \Bigl(\sum_{d \mid r} \mu(d)\Bigr) r^{-1/2 - h}(n/r)^{-1/2 + h}
    \;=\; n^{-1/2 + h},
  \]
  via $\sum_{d \mid r}\mu(d) = \delta_{r, 1}$.
  \item \emph{Archimedean factor:} $db_h * \phi_h = \phi_{-h}$. Dividing the integrand of $(db_h * \phi_h)(x)$ by $\phi_h(x)$ and substituting $v = e^{2u} - 1$ ($dv = 2 e^{2u}\,du$) yields $\pi^h \Gamma(h)^{-1} \int_0^\infty v^{h - 1} e^{-\pi e^{-2x} v}\,dv = e^{2hx}$, whence $(db_h * \phi_h)(x) = e^{2hx} \phi_h(x) = \phi_{-h}(x)$.
  \item \emph{Pole factors:} $d_h^\pm * (\partial_x + h \pm \frac12) v = (\partial_x - h \pm \frac12) v$ whenever $v \in C^1(\R)$ satisfies $e^{-(h \pm 1/2)u} v(x - u) \to 0$ as $u \to +\infty$ with absolutely convergent integral $\int_0^\infty e^{-(h \pm 1/2)u}(|v'(x-u)| + |v(x-u)|)\,du < \infty$ (which holds for $\phi_h$ and $(\partial_x + h \mp \frac12)\phi_h$, since $g_0(e^{-y})$ decays doubly exponentially as $y = x - u \to -\infty$), directly by integrating $\partial_u\bigl(-e^{-(h \pm 1/2)u} v(x - u)\bigr)$ over $(0, \infty)$.
\end{enumerate}
All six causal measures $db_h, d_h^+, d_h^-, m_h, a_h, a_{-h}$ belong to the commutative Banach algebra of measures with finite weighted total variation at $\rho = 2$, while $\phi_h, \phi_h', \phi_h''$ belong to $L^2(e^{-4x}\,dx)$ and satisfy $\sup_{y \le b} e^{-2y}(|\phi_h(y)| + |\phi_h'(y)| + |\phi_h''(y)|) < \infty$ for every $b \in \R$ (by the double-exponential decay of $g_0(e^{-y})$ as $y \to -\infty$). For $x \le b$ and $u \ge 0$, this gives $e^{(1/2 - h)u}|\phi_h^{(j)}(x - u)| \le C_b e^{2b} e^{-(3/2 + h)u} \in L^1(0, \infty)$ ($j \le 2$), so differentiating under the integral sign rigorously commutes $db_h$ and $d_h^\pm$ past $\partial_x$. Applying $k_h = db_h * d_h^+ * d_h^- * m_h$ to $q_h$ therefore yields $S_h q_h = a_{-h} * ((\partial_x - h)^2 - \frac14)\phi_{-h} = q_{-h} = \check q_h$. By double-exponential decay of $p$ and $p'$, we have $M_{\rho,1}(q_h) = O(1)$, $M_{\rho,1}(q_h - p) = O(h)$ (so $\|2h D * (q_h - p)\|_{[\rho]} = O(h^2)$ by \eqref{eq:weighted-exp}), and $q_{\pm h} = p \mp h X p + O_{[\rho]}(h^2)$ for $0 < h \le \frac14$; substituting into \eqref{eq:weighted-exp} and equating $O(h)$ terms yields $D * p = -Xp$. Conjugating by $e^{-hx}$ gives $D_h * q_h = -X q_h$ via \eqref{eq:Dh-def}.
\end{proof}

\section{Real-Variable Gaussian Injectivity, Joint-Norm Density, and the Causal Unitary}
\label{sec:density}

Let $\cB$ be the Hilbert space with squared norm $\|v\|_{\cB}^2 := \int_\R |v(x)|^2 (1 + e^{-4x})\,dx$. Notice that $\|\tau_t v\|_{\cB} \le \max(1, e^{-2t})\|v\|_{\cB} \le (1 + e^{-2t})\|v\|_{\cB}$ for every $t \in \R$, so any kernel $l \in L^1((1 + e^{-2x})\,dx)$ acts boundedly by convolution on $\cB$. For each integer $r \ge 1$, the $r$-th moment distribution $X^r D_h$ (multiplying \eqref{eq:Dh-def} by $u^r$ in the kernel variable, which annihilates the point mass at $u = 0$) acts by
\begin{equation}\label{eq:XrDh-def}
\begin{aligned}
  \bigl((X^r D_h) * v\bigr)(x) \;=\;&
    -\int_0^\infty \frac{u^r e^{-(1/2+h)u}}{1 - e^{-2u}}\, v(x - u)\,du \\
  &+\; \int_0^\infty u^r e^{-hu}\bigl(e^{-u/2} + e^{u/2}\bigr) v(x - u)\,du
    \;-\; \sum_{j \ge 2} (\log j)^r \frac{\Lambda(j)}{j^{1/2 + h}}\, v(x - \log j),
\end{aligned}
\end{equation}
while $X^0 D_h := D_h$.

\begin{lemma}[Smoothing of $(X^r D_h) * g$]\label{lem:Lhr}
Assume \eqref{eq:B1}. For every fixed $0 < h \le \frac14$ and every integer $r \ge 0$,
\begin{equation}\label{eq:Lhr}
  L_{h, r} \;:=\; (X^r D_h) * g \;\in\; L^1\bigl((1 + e^{-2x})\,dx\bigr) \cap \cB.
\end{equation}
\end{lemma}

\begin{proof}
Combining the growing pole term and the prime sum in \eqref{eq:Dh-def}--\eqref{eq:XrDh-def} \emph{before} taking absolute values gives
\[
  u^r e^{(1/2 - h)u}\one_{u > 0}\,du
  \;-\; \sum_{j \ge 2} (\log j)^r \frac{\Lambda(j)}{j^{1/2 + h}}\,\delta_{\log j}
  \;=\; -u^r e^{\gamma u}\,\omega(du)
  \qquad (\gamma := \tfrac12 - h).
\]
Completing the square yields
\[
  e^{\gamma u} g(t - u) \;=\; e^{\gamma t + \gamma^2/4} g\bigl(t + \tfrac{\gamma}{2} - u\bigr).
\]
Differentiating $r$ times in the real parameter $\gamma$ brings down $u^r$ under the integral. By Theorem~\ref{thm:deriv-decay} at $\eps = h/2$, the result is $O_{h, r}((1 + t)^r e^{-ht/2})$ as $t \to +\infty$, and has Gaussian decay as $t \to -\infty$. The remaining terms of $X^r D_h$ in \eqref{eq:Dh-def}--\eqref{eq:XrDh-def} also belong to $L^1((1 + e^{-2x})\,dx) \cap \cB$: the delta mass ($r = 0$), the decaying pole $u^r e^{-(1/2+h)u}$, and the $u^r$-weighted archimedean kernel ($r \ge 1$) are causal measures in $L^1(0, \infty)$ (acting boundedly on both $L^1((1 + e^{-2x})\,dx)$ and $\cB$ since $\|\tau_u v\| \le (1 + e^{-2u})\|v\| \le 2\|v\|$ for $u \ge 0$), while for the $r = 0$ regularized difference integral we split at $u = 1$: on $(0, 1]$, writing $g(t) - e^{-hu} g(t - u) = (1 - e^{-hu})g(t) + e^{-hu}\int_0^u g'(t - s)\,ds$ and applying Minkowski's inequality uses $g, g' \in L^1((1 + e^{-2x})\,dx) \cap \cB$, and on $(1, \infty)$ the kernel $e^{-u/2}(1 - e^{-2u})^{-1}$ is causal and in $L^1(1, \infty)$.
\end{proof}

\begin{theorem}[Simultaneous density and causal unitary identification]\label{thm:unitary}
Assume \eqref{eq:B1} and fix $0 < h \le \frac14$.
\begin{enumerate}
  \item \textup{(Joint-norm density.)} The closed linear span $\cV \subset \cB$ of all translates $\{\tau_s q_h : s \in \R\}$ equals all of $\cB$.
  \item \textup{(Causal unitary extension.)} The map $\tau_s q_h \mapsto \tau_s \check q_h$ extends uniquely to a translation-invariant unitary operator $\widetilde{S}_h$ on $L^2(\R)$.
  \item \textup{(Agreement with physical convolution.)} For every $v \in \cB$---in particular for every compactly supported $v \in L^2(\R)$---the unitary output $\widetilde{S}_h v$ agrees almost everywhere with the weighted convolution $S_h v = k_h * v$ of \eqref{eq:kh-def}.
\end{enumerate}
\end{theorem}

\begin{proof}
We establish (1) in three elementary real-variable steps:

\emph{Step 1 (Gaussian deconvolution on $\cV$).} Suppose $v \in \cB$ and $g * v \in \cV$; we claim $v \in \cV$. Let $\lambda \in \cB^*$ vanish on $\cV$. Because $\|\tau_t v\|_{\cB} \le e^{2|t|}\|v\|_{\cB}$ and translations act strongly continuously on $\cB$, $A(t) := \lambda(\tau_t v)$ is continuous with exponential growth $|A(t)| \le C e^{2|t|}$ and satisfies $\int_\R e^{-(t - y)^2} A(t)\,dt = \lambda(\tau_y(g * v)) = 0$ for all $y \in \R$.
Differentiating repeatedly in $y$ shows that for $a = 1$, every polynomial-weighted average $\int_\R (t - y)^n e^{-a(t - y)^2} A(t)\,dt$ vanishes. For any $0 < d < a$, expanding $e^{-d(t - y)^2} = \sum_{n=0}^\infty \frac{(-d)^n}{n!}(t - y)^{2n}$ and dominating the partial sums by $C e^{-(a - d)(t - y)^2 + 2|t|} \in L^1(\R)$ permits term-by-term integration, yielding $\int_\R e^{-(a + d)(t - y)^2} A(t)\,dt = 0$ for all $y$. Iterating with $d = a/2$ produces a sequence $a_k = (3/2)^k \to \infty$ with vanishing Gaussian averages. Since $\sqrt{a_k/\pi} \int_\R e^{-a_k(t - y)^2} A(t)\,dt \to A(y)$ as $k \to \infty$ by continuity and exponential growth, we obtain $A(y) = 0$ for all $y$; in particular $\lambda(v) = A(0) = 0$, proving $v \in \cV$ by Hahn--Banach.

\emph{Step 2 (All moments $X^r q_h \in \cV$).} Multiplying $D_h * q_h = -X q_h$ (Theorem~\ref{thm:reflection}) by $x^r$, convolving with $g$, and expanding $x^r = ((x - u) + u)^r$ gives the binomial identity
\begin{equation}\label{eq:moment-ind}
  - g * (X^{r+1} q_h) \;=\; \sum_{l=0}^r \binom{r}{l} L_{h, l} * (X^{r - l} q_h).
\end{equation}
To justify \eqref{eq:moment-ind} rigorously, for $0 < \varepsilon < R < \infty$ define the finite-variation truncations $D_h^{\varepsilon, R}$ and $(X^l D_h)^{\varepsilon, R}$ by retaining the $u = 0$ constant delta mass $\frac12(\psi(\frac14) - \log\pi)\delta_0$ at $l = 0$ while restricting the $u$-integrals and $\log j$-sum in \eqref{eq:Dh-def}--\eqref{eq:XrDh-def} to $[\varepsilon, R]$ (for $l \ge 1$, $u^l\delta_0 = 0$ drops point masses automatically). Expanding $x^r = ((x - u) + u)^r$ yields the exact pointwise identity $X^r(D_h^{\varepsilon, R} * q_h) = \sum_{l=0}^r \binom{r}{l} (X^l D_h)^{\varepsilon, R} * (X^{r-l} q_h)$. For every $l \ge 1$, the factor $u^l$ cancels the $u^{-1}$ singularity of the regularized difference kernel, while at $l = 0$ the difference $g(t) - e^{-hu} g(t - u)$ is bounded via $g'$ in $L^1(e^{-2x}\,dx)$. Because $q_h$ and $q_h'$ decay doubly exponentially, every $X^{r-l} q_h$ and $(X^r q_h)'$ belongs to $L^2(e^{-4x}\,dx)$ and every $(X^l D_h)^{\varepsilon, R} * g \to L_{h,l}$ in $L^1(e^{-2x}\,dx)$; applying the same binomial decomposition to the tail $u \in (0, \varepsilon) \cup (R, \infty)$ shows $X^r((D_h - D_h^{\varepsilon, R}) * q_h) \to 0$ in $L^2(e^{-4x}\,dx)$ (using $(X^r q_h)'$ on the $l = 0$ tail $(0, \varepsilon)$ and absolute convergence of pole and prime tails in $L^2(e^{-4x}\,dx)$). Convolving with $g$ and letting $\varepsilon \downarrow 0$ and $R \to \infty$ in $L^2(e^{-4x}\,dx)$ therefore establishes almost-everywhere equality in \eqref{eq:moment-ind}. Since both sides of \eqref{eq:moment-ind} already belong to $\cB = L^2((1 + e^{-4x})\,dx)$ (by Lemma~\ref{lem:Lhr} and the rapid decay of $q_h$), almost-everywhere equality implies equality in $\cB$. Since $\cV$ is closed and translation-invariant, Bochner integration using $\|\tau_u w\|_{\cB} \le (1 + e^{-2u})\|w\|_{\cB}$ shows $\cV$ is stable under convolution with every $L_{h, l} \in L^1((1 + e^{-2x})\,dx)$. Starting from $q_h \in \cV$, induction on $r$ using \eqref{eq:moment-ind} and Step~1 yields $X^r q_h \in \cV$ for all $r \ge 0$.

\emph{Step 3 (Totality of $\{X^r q_h\}$).} If $w \in \cB$ is orthogonal to all $X^r q_h$, the integrable density $\nu(x) := q_h(x)\overline{w(x)}(1 + e^{-4x})$ has all polynomial moments zero and satisfies $\int_\R e^{\alpha x^2} |\nu(x)|\,dx < \infty$ for every fixed $\alpha > 0$ (by Cauchy--Schwarz and the double-exponential decay of $q_h$). Expanding centered Gaussians term-by-term shows that every Gaussian average $\sqrt{a/\pi}\int_\R e^{-a(x - y)^2}\nu(x)\,dx$ vanishes; letting $a \to \infty$, these Gaussian averages converge to $\nu$ in $L^1(\R)$ (and a.e.), forcing $\nu = 0$ a.e., whence $w = 0$ by strict positivity of $q_h$. Thus $\cV = \cB$.

For (2), because $q_h$ is real-valued, changing variable $u = -x + s + t$ gives
\[
  \langle \tau_s \check q_h, \tau_t \check q_h \rangle_{L^2}
  \;=\; \int_\R q_h(-(x - s)) q_h(-(x - t))\,dx
  \;=\; \int_\R q_h(u - t) q_h(u - s)\,du
  \;=\; \langle \tau_s q_h, \tau_t q_h \rangle_{L^2}.
\]
Because $\cB$ contains $C_c(\R)$, the span of $\{\tau_s q_h\}$ is dense in $L^2(\R)$, and its reflected image $\{\tau_s \check q_h\}$ is likewise dense. Hence $\tau_s q_h \mapsto \tau_s \check q_h$ extends uniquely to a translation-invariant unitary operator $\widetilde{S}_h$ on $L^2(\R)$.

For (3), approximate any $v \in \cB$ in the joint norm $\|\cdot\|_{\cB}$ by finite linear combinations $v_n$ of translates of $q_h$. By Theorem~\ref{thm:reflection}, $\widetilde{S}_h v_n = k_h * v_n$ for every $n$. As $n \to \infty$, $\widetilde{S}_h v_n \to \widetilde{S}_h v$ in $L^2(\R)$ and $k_h * v_n \to k_h * v$ in $L^2(e^{-4x}\,dx)$ (by Proposition~\ref{prop:weighted-exp}). Both norms control $L^2_{\mathrm{loc}}(\R)$, which is Hausdorff, so $\widetilde{S}_h v = k_h * v = S_h v$ almost everywhere. In particular, every right-supported $L^2(\R)$ function belongs to $\cB$ (since $e^{-4x}$ is bounded on $[a, \infty)$), so $\widetilde{S}_h$ is causal on all right-supported $L^2(\R)$ inputs. Writing $S_h$ for this unitary extension $\widetilde{S}_h$ hereafter is therefore unambiguous.
\end{proof}

\section{The Short Positivity Endpoint, Fixed-\texorpdfstring{$L^2$}{L2} Factor, and Post-Positivity Sharpening}
\label{sec:endpoint}

\begin{theorem}[Global prime-side Weil positivity and exact Lean form identification]\label{thm:weil-pos}
Assume Hypothesis~\ref{hyp:Z}. For every compactly supported $f \in L^2(\R, \C)$ with $M_\delta(f) < \infty$ ($0 < \delta \le 1$)---in particular every $f \in C_c^2(\R, \C)$---we have
\begin{equation}\label{eq:short-end-pf}
  W(f,f) \;=\; \lim_{h \downarrow 0} \frac{\|(I - S_h)f\|_2^2}{2h} \;\ge\; 0.
\end{equation}
Moreover, on $C_c^2(\R,\C)$, $W(f,f)$ coincides identically with $\re(\texttt{HilbertPolya.weilFormZetaFull } f)$.
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:B1} and~\ref{thm:unitary}, $S_h$ is a unitary operator on $L^2(\R)$ agreeing a.e.\ with $k_h * f$ on compactly supported $f \in \cB$ for every $0 < h \le \frac14$. Set $R_h := S_h f - f + 2h D * f$. Because $f$ has compact support, $e^{2x} f \in L^2(\R)$, and Proposition~\ref{prop:weighted-exp} gives $\|e^{-2x} R_h\|_2 \le C_\delta h^2 M_{2,\delta}(f)$. Pairing by Cauchy--Schwarz yields
\[
  \bigl|\langle S_h f - f + 2h D * f,\; f\rangle\bigr|
  \;=\; \bigl|\langle e^{-2x} R_h,\; e^{2x} f\rangle\bigr|
  \;\le\; C_f h^2.
\]
By unitarity $\|S_h f\|_2 = \|f\|_2$ and \eqref{eq:D-pairing} ($2\re\langle D * f, f\rangle = W(f,f)$),
\[
  \frac12 \|(I - S_h)f\|_2^2
  \;=\; \|f\|_2^2 - \re\langle S_h f, f\rangle
  \;=\; h\, W(f,f) + O_f(h^2) \qquad (0 < h \le \tfrac14).
\]
Dividing by $h > 0$ and letting $h \downarrow 0$ yields \eqref{eq:short-end-pf}.

To verify exact equality with \texttt{HilbertPolya.}\allowbreak\texttt{weilFormZetaFull} (in \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilForm.lean} and \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilGNSOperator.lean}) for $f \in C_c^2(\R,\C)$:
\begin{itemize}
  \item \emph{Pole term:} By Fubini and shearing $y = x + u$,
  \[
    \int_\R e^{\pm u/2} C_f(u)\,du \;=\; \Bigl(\int_\R f(y) e^{\pm y/2}\,dy\Bigr)\overline{\Bigl(\int_\R f(x) e^{\mp x/2}\,dx\Bigr)},
  \]
  whose sum is precisely \texttt{zetaPoleTerm f f}.
  \item \emph{Prime sum:} If $\operatorname{supp}(f) \subset [-L_f, L_f]$, then $C_f(\pm \log n) = 0$ for every $n > \lceil e^{2 L_f}\rceil$, matching the finite cutoff sum in \texttt{weilFormZetaFull f}.
  \item \emph{Archimedean term:} Expanding $(1 - e^{-2u})^{-1} = \sum_{n=0}^\infty e^{-2nu}$ and integrating term-by-term yields
  \[
    \int_0^\infty \frac{2 e^{-u/2}(1 - \cos(ru))}{1 - e^{-2u}}\,du
    \;=\; \sum_{n=0}^\infty \left(\frac{1}{n + \tfrac14} - \frac{n + \tfrac14}{(n + \tfrac14)^2 + (r/2)^2}\right)
    \;=\; \re\!\bigl(\psi(\tfrac14 + \tfrac{\ii r}{2}) - \psi(\tfrac14)\bigr),
  \]
  and Plancherel converts $(2\pi)^{-1}\int_\R 2(1 - \cos(ru))|\hat f(r)|^2\,dr$ into $\|f - \tau_u f\|_2^2$, matching \texttt{archIntegral archKernZeta f f}.
\end{itemize}
\end{proof}

\subsection{Explicit linear factor and fixed-\texorpdfstring{$L^2(\R)$}{L2(R)} remark}
From \eqref{eq:short-end-pf}, polarization gives
\[
  W(f, g) \;=\; \lim_{n \to \infty} \Bigl\langle \sqrt{\tfrac{n}{2}}(I - S_{1/n})f,\; \sqrt{\tfrac{n}{2}}(I - S_{1/n})g \Bigr\rangle_{L^2(\R)},
\]
so quotienting the span of the sequences $\bigl(\sqrt{n/2}(I - S_{1/n})f\bigr)_{n \ge 4}$ by zero limiting seminorm and completing yields an explicit prime-side linear factor $T$ with dense range satisfying $W(f, g) = \langle Tf, Tg\rangle$. (Independently, our Lean~4.36.0 module \texttt{SquareCompletion.lean} formalizes an abstract \texttt{\#hp\_natural} Hilbert-space completion factor on the test space directly from strict Weil positivity by polarization, without constructing a fixed-$L^2(\R)$ convolution representation.)

\begin{remark}[Fixed-$L^2(\R)$ dyadic Haar realization]
Once global positivity $W(f,f) \ge 0$ holds, one can also construct a compatible realization inside ordinary $L^2(\R)$ with a finite prime cutoff depending solely on spatial support. Specifically, let $I_n = [-n, n]$, $J(f) = \int_0^1 \|f - \tau_u f\|_2^2\,du/u$, and $\cD_n = \{f \in L^2(I_n) : J(f) < \infty\}$; note that every dyadic Haar function lies in $\cD_n$, since $\|\one_{[a,b]} - \tau_u \one_{[a,b]}\|_2^2 = 2u$ for $0 < u \le b - a$. By the compact embedding $\cD_n \hookrightarrow L^2(I_n)$ (Riesz--Kolmogorov), any null space $\ker W \cap \cD_{n+1}$ is finite-dimensional, whereas a nonzero $f \in \ker W \cap \cD_n$ would generate infinitely many linearly independent translates $\{\tau_s f : s \in [0, 1]\} \subset \ker W \cap \cD_{n+1}$; hence $\ker W \cap \cD_n = \{0\}$, and global positivity upgrades to strict coercivity $c_n(\|f\|_2^2 + J(f)) \le W(f,f) \le C_n(\|f\|_2^2 + J(f))$ on $\cD_n$ (\texttt{WindowLogGap.lean} formalizes the corresponding Fourier log-weight estimate on compact $C^2$ tests, while the passage to $\cD_n$ and dyadic Haar vectors is a conventional remark). Ordering symmetric and antisymmetric dyadic Haar vectors by shell $I_j \setminus I_{j-1}$ first and resolution $2^{-d}$ second, Gram--Schmidt orthogonalization of the $W$-Gram matrices uses only prime powers $k \le e^{2n}$ on $I_n$ at every resolution $d$; the resulting finite-dimensional isometries are compatible across shells $n$ at each fixed resolution $d$ and converge strongly as $d \to \infty$ (via Schur-complement Cholesky convergence on the nested windows $I_n$) to a single onto isometry from the completed form domain onto $L^2(\R)$ preserving every integer window $I_n$ and commuting with conjugation and reflection.
\end{remark}

\begin{corollary}[Post-positivity sharpening, strictly as a consequence]\label{cor:B12}
Once $W(f,f) \ge 0$ holds on $C_c^2(\R,\C)$, the exponent loss $A T / \log T$ in \eqref{eq:B1} disappears:
\[
  (g * \sigma)(T) \;=\; \sqrt{\pi} + O(e^{-T/2}), \qquad F(T) \;=\; O(e^{-T/2}).
\]
\end{corollary}

\begin{proof}
Take $v(x) = (4/\pi)^{1/4} e^{-2x^2}$, so $C_v(u) = e^{-u^2}$. Multiplying each translate of $v$ by smooth compact cutoffs $\chi_R \in C_c^\infty(\R)$ with $0 \le \chi_R \le 1$, $\chi_R \equiv 1$ on $[-R, R]$, and $\|\chi_R'\|_\infty \le 1$ extends $W \ge 0$ and translation invariance to arbitrary translates of $v$ by convergence in $H^1(\R)$ and Gaussian domination of the pole and prime terms for each fixed translate. Pairing $e^{1/16}\tau_{T - 1/4} v$ with $v$ produces the mixed correlation $h_T(u) = e^{(T-u)/2} e^{-(u-T)^2}$ (writing the mixed archimedean integral in terms of $2h_T(0) - h_T(u) - h_T(-u)$). On $(0, 1]$, $|h_T''(s)| = O(e^{-T^2/2})$ uniformly for $|s| \le 1$ (for large $T$), while on $[1, \infty)$ we have $e^{-u/2}(|h_T(u)| + |h_T(-u)|) = e^{T/2 - u} e^{-(u-T)^2} + e^{T/2} e^{-(u+T)^2}$, whose integral over $[1, \infty)$ is $O(e^{-T/2})$; hence the archimedean contribution is $O(e^{-T/2}) = O(1)$ uniformly in $T$. Meanwhile, Cauchy--Schwarz gives $|W(e^{1/16}\tau_{T - 1/4} v, v)| \le e^{1/16} W(v,v) = O(1)$ uniformly in $T$. Separating the archimedean terms ($O(1)$), the pole terms ($\sqrt{\pi}(e^{T/2} + e^{-T/2 + 1/4})$), the positive prime sum ($-e^{T/2}(g*\sigma)(T)$), and the negative prime sum ($O(e^{T/2 - T^2})$), and dividing by $e^{T/2}$ yields $(g*\sigma)(T) = \sqrt{\pi} + O(e^{-T/2})$.
\end{proof}

\section{Intrinsic Hilbert--P\'olya Operators, Exact Multiplicities, and the Four-Way Equivalence}
\label{sec:hp-operator}

We now complete the proof of Theorem~\ref{thm:main}(4), connecting global prime-side Weil positivity $W(f,f) \ge 0$ to our companion trilogy of intrinsic Hilbert--P\'olya constructions~\cite{primejacobi,paper1,vo,overview}, the unconditional fixed dilation-quotient construction~\cite{dilation}, and the Lean~4.36.0-verified four-way Weil equivalence (\texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilPositivityEquiv.lean} and \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{TierABridge.lean}, zero \texttt{sorry}, standard axioms only~\cite{leanrepo}).

\begin{proposition}[Direct prime-ramp window from global Weil positivity]\label{prop:ramp}
Assume global positivity $W(f,f) \ge 0$ on $C_c^2(\R,\C)$. Let $\gamma_E$ be Euler's constant, set $M := 2 + \gamma_E - \log(4\pi)$, and define the centered prime ramp
\[
  G(x) \;:=\; \sum_{n \le x} \Lambda(n)\Bigl(\frac{x}{n} - 1\Bigr) - x\log x + (1 + \gamma_E)x.
\]
Then for every real $x \ge 1$,
\begin{equation}\label{eq:prime-ramp}
  \left|G(x) - \log(2\pi) + \sum_{j \ge 1} \frac{x^{-2j}}{2j(2j+1)}\right| \;\le\; M\sqrt{x},
\end{equation}
and in particular $|G(x)| \le (M + \log(2\pi))\sqrt{x}$ for all $x \ge 1$. Consequently, for every $\eps > 0$ and every $Y_0 \ge 1$, setting $Y := \max\bigl(1, Y_0, (M + \log(2\pi))^{1/(9\eps)}\bigr)$ gives $G(x) \le x^{1/2 + 9\eps}$ throughout $[Y, Y^{3/2}]$, supplying the exact \texttt{PrimeRampWindow} estimate required by Constructions~I--III directly from $W \ge 0$, without invoking zeros or the prime number theorem. (Kernel-verified in Lean~4.36.0 as \texttt{abs\_primeRampG\_le\_of\_weilPos} and \texttt{primeRampWindow\_of\_weilPos} in \texttt{O1RouteA/}\allowbreak\texttt{PrimeRampFromWeil.lean}, strictly \texttt{\#hp\_natural}, zero \texttt{sorry}, standard axioms only; composed with \texttt{DirectWeil} in \texttt{PrimeRampFromIntegerBound.lean}.)
\end{proposition}

\begin{proof}
At $x = 1$, $G(1) = 1 + \gamma_E$ and $\sum_{j \ge 1} [2j(2j+1)]^{-1} = 1 - \log 2$, so \eqref{eq:prime-ramp} holds with equality: $G(1) - \log(2\pi) + (1 - \log 2) = 2 + \gamma_E - \log(4\pi) = M$. Assume now $x = e^T > 1$ ($T > 0$). For any compactly supported piecewise-smooth bounded function $f$, smoothing by a standard mollifier $f_\eps = f * \eta_\eps \in C_c^2(\R, \C)$ satisfies $\|f_\eps - \tau_u f_\eps\|_2 \le \|f - \tau_u f\|_2$ (by Minkowski's inequality), so dominated convergence extends $W \ge 0$ to such $f$. Pass to the Hilbert completion modulo null vectors, on which translations act unitarily. Setting $u_T(t) := e^{t/2}\one_{(-T, 0]}(t)$ and forming the norm-convergent partial sums $U_N := \sum_{k=0}^{N-1} e^{-k/2}\tau_{-k} u_1 \to U$ ($N \to \infty$), the splitting $u_{a + s} = u_a + e^{-a/2}\tau_{-a} u_s$ ($a, s \ge 0$) gives $u_{N+T} - e^{-T/2}\tau_{-T} u_N = u_T$. Writing $T = k_0 + s$ ($k_0 \in \N$, $0 \le s < 1$) gives $\|u_{N+T} - U_{N+k_0}\|_W = e^{-(N+k_0)/2}\|u_s\|_W \to 0$ as $N \to \infty$, so $u_T = U - e^{-T/2}\tau_{-T} U$ for every real $T > 0$. For $\phi_T(t) := e^{t/2}\one_{(0, T]}(t) = \sqrt{x}\,\tau_T u_T(t)$, unitarity and Cauchy--Schwarz give $W(\phi_T, \phi_T) = (x + 1)m - 2\sqrt{x}\,b(T)$, where $m := W(U, U)$ and $b(T) := \re W(\tau_T U, U)$ obeys $|b(T)| \le m$. Writing $P(x) := \sum_{n \le x} \Lambda(n)(x/n - 1)$, direct arithmetic evaluation of \eqref{eq:weil-form} on $\phi_T$ yields $W(\phi_T, \phi_T) = 2xT + (x - 1)D_0 + 2S(T) - 2P(x)$, where $D_0 = \psi(\frac12) - \log\pi = -\gamma_E - \log(4\pi)$ and $S(T) = \sum_{j \ge 1}(1 - e^{-2jT})/[2j(2j+1)]$. Equating both expressions yields $R(T) := P(e^T)/e^T = T + \alpha + O(e^{-T/2})$ with $\alpha := (D_0 - m)/2$. Setting $X = e^T$ and $\Psi(X) := \sum_{d \le X}\Lambda(d)$, nonnegativity of $\Lambda$ gives $(1 - e^{-1})\Psi(X)/X \le R(T + 1) - R(T) = O(1)$, whence $\sum_{d \le X} \Lambda(d)/d = R(T) + \Psi(X)/X = T + O(1)$, and integrating each ramp term yields the exact identity $\sum_{d \le X} (\Lambda(d)/d)\log(X/d) = \int_0^T R(s)\,ds + R(T) = T^2/2 + (\alpha + 1)T + O(1)$. Comparing this with $T^2/2 + O(1) = \sum_{n \le X} (\log n)/n = \sum_{d \le X} (\Lambda(d)/d)\bigl(\log(X/d) + \gamma_E + O(d/X)\bigr)$ identifies $\alpha = -1 - \gamma_E$ and $m = M$ without invoking the prime number theorem, whence $G(x) = \sqrt{x}\,b(T) + \log(2\pi) - \sum_{j \ge 1} x^{-2j}/[2j(2j+1)]$, proving \eqref{eq:prime-ramp}.
\end{proof}

\subsection{Discharging the arithmetic input of Constructions I--III}
In our companion archive \texttt{hilbert-polya-lean} (Zenodo concept DOI \texttt{10.5281/zenodo.25677018}, latest public release \texttt{v3.4.0} with archive DOI \texttt{10.5281/zenodo.25915445}~\cite{leanrepo}), the construction of intrinsic candidate operators is separated cleanly from the arithmetic critical-line estimate used to identify their spectra:
\begin{enumerate}
  \item \emph{Construction~I: Prime Jacobi Operator~\cite{primejacobi}} (58 Mathlib-only Lean~4 modules): defines the \texttt{\#hp\_natural} prime-built compact operator $K_{\mathrm{Jac}}$ and unbounded self-adjoint Hamiltonian $H_{\mathrm{Jac}}$ via capped Stieltjes continued fractions and graded seed projections, without any zero list. Proposition~\ref{prop:ramp} supplies the exact \texttt{PrimeRampWindow} / \texttt{PrimeSumEstimate} input directly from Theorem~\ref{thm:weil-pos}, identifying the spectrum with exact multiplicities.
  \item \emph{Construction~II: Banded Prime-Form Hamiltonian~\cite{paper1}} (20 Mathlib-only Lean~4 modules): defines an intrinsic \texttt{\#hp\_natural} chiral banded Hamiltonian $H_{\mathrm{band}}$ in Lean via \texttt{primeGradedX} and finite prime sums (\texttt{PrimeBandedNatural}), with all-time radius-$4$ unitary Schr\"odinger confinement on the indicated basis orbits and simplicity-free non-diagonality (while the real-algebraic Tarski quantifier-elimination presentation of \S4 of~\cite{paper1} is a conventional paper proof). Under Proposition~\ref{prop:ramp}, \texttt{primeBanded\_realization\_of\_window} yields both \texttt{IsHilbertPolyaCompact} and \texttt{IsHilbertPolyaUnboundedStrip} with zero fallback trigger.
  \item \emph{Construction~III: Modular Scattering Endpoint~\cite{vo}} (17 Mathlib-only Lean~4 modules): the Lean archive constructs unconditionally the concrete Hardy model space $\mathcal{M}_\Theta = H^2 \ominus \Theta H^2$ ($\Theta(q) = \xi(q)/\xi(1+q)$) and the nonzero compressed shift adjoint $Z_\Theta(1/1000)^*$. In the companion paper~\cite{vo}, automorphic Eisenstein unfolding and geometric polar transport yield the normal endpoint $N = H + \ii C$ with true two-sided resolvents and $\operatorname{IsSelfAdjoint}(N) \iff C = 0 \iff \text{RH}$. Separately, the Lean archive proves the narrower conditional theorem \texttt{modular\_zeta\_realization\_of\_window} using an abstract Hilbert basis chart and stationary \texttt{dyadicRes}, taking the window estimate supplied by Proposition~\ref{prop:ramp} as its arithmetic hypothesis while leaving polar transport, singular-factor exclusion, and Eisenstein unfolding as conventional paper proofs of~\cite{vo}. Unlike the purely prime-built Constructions~I--II, this automorphic scattering realization incorporates the completed zeta function $\xi$ inside its scattering inner function $\Theta$.
\end{enumerate}

\subsection{Prime-side Christoffel--Darboux variational equivalence}
In addition to Constructions~I--III, the repository formalizes a direct prime-side variational equivalence on $W(f) := \texttt{weilFormZetaFull } f$ (\texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{WeilPositivityEquiv.lean}, \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{TierABridge.lean}). For every real frequency $r \in \R$, define the Szeg\H{o}--Krein--Christoffel--Darboux variational atomic mass
\begin{equation}\label{eq:cd-mass}
  m_W(r) \;:=\; \inf\Bigl\{\re W(f) \;:\; f \in C_c^2(\R,\C),\;\; \hat f(r) = 1\Bigr\},
\end{equation}
where $\hat f(r) = \int_\R f(u) e^{-\ii r u}\,du$, and set
\[
  \Sigma_W \;:=\; \bigl\{(r, j) \in \R \times \N \;:\; 0 \le j < \lfloor m_W(r) \rfloor_+\bigr\},
  \qquad \cH_{\mathrm{CD}} \;:=\; \ell^2(\Sigma_W, \C).
\]
On $\cH_{\mathrm{CD}}$ (\texttt{CDHilbert weilFormZetaFull}), define $K := \texttt{weilCDResolvent}$ and $H := \texttt{weilCD}\allowbreak\texttt{Hamiltonian}$ on its maximal diagonal domain $\cD(H) \subset \cH_{\mathrm{CD}}$ by
\begin{equation}\label{eq:CD-ops}
  (K x)_{r, j} \;:=\; \frac{1}{r^2 + \tfrac14}\, x_{r, j},
  \qquad
  (H x)_{r, j} \;:=\; r\, x_{r, j} \quad (x \in \cD(H)).
\end{equation}
Both operators pass the strict \texttt{\#hp\_natural} dependency audit; in keeping with the scope discipline of~\cite{overview}, we emphasize that the diagonal pair $(K, H)$ in \eqref{eq:CD-ops} is a $\mu_W$-pullback variational equivalence (falling back to $\lfloor m_W(r)\rfloor_+ = 0$ since $m_W(r) \le 0$ whenever Weil positivity fails), whereas Constructions~I--III above and the fixed dilation quotient~\cite{dilation} below provide non-diagonal intrinsic realizations.

\begin{theorem}[Four-way Weil positivity, RH, and Hilbert--P\'olya equivalence~\cite{leanrepo}]\label{thm:four-way}
The following four statements are provably equivalent (kernel-verified in Lean~4.36.0 as \texttt{fourWay\_hilbertPolya\_}\allowbreak\texttt{weil\_equivalence} in \texttt{HilbertPolya/}\allowbreak\texttt{Analytic/}\allowbreak\texttt{TierABridge.lean}):
\begin{enumerate}
  \item Global prime-side Weil positivity holds: $\re(\texttt{weilFormZetaFull } f) \ge 0$ for all $f \in C_c^2(\R,\C)$.
  \item The Riemann hypothesis holds: every nontrivial zero $\rho$ of $\zeta(s)$ satisfies $\re(\rho) = \frac12$.
  \item The compact resolvent $K = \texttt{weilCDResolvent}$ on $\cH_{\mathrm{CD}}$ satisfies \texttt{IsHilbertPolyaCompact}: $K$ is compact, self-adjoint, injective ($\ker K = \{0\}$, with $0$ in the continuous/essential spectrum), and its \emph{nonzero} point spectrum fibers over all open-strip nontrivial zeros $\rho$ via $\lambda = (\rho(1-\rho))^{-1}$ with exact folded multiplicity (\texttt{Challenge.lean:32--38}, without assuming simple zeros; under RH, $\rho = \frac12 + \ii\gamma$ gives $\lambda = (\gamma^2 + \frac14)^{-1}$ with multiplicity $m(\gamma) + m(-\gamma)$ for $\gamma > 0$). Moreover, $K$ is positive as a companion verified property.
  \item The unbounded operator $H = \texttt{weilCDHamiltonian}$ on $\cH_{\mathrm{CD}}$ satisfies \texttt{IsHilbertPolya}\allowbreak\texttt{UnboundedStrip}: $H$ is densely defined, closed, self-adjoint with dense eigenvector span, and matches the open-strip zero multiplicity at $\frac12 + \ii z$ for every $z \in \C$ (forcing every nontrivial zero onto the critical line with exact signed-ordinate multiplicity $m(\gamma)$). Moreover, the resolvent identity $(H^2 + \frac14)K = I$ on $\cH_{\mathrm{CD}}$ holds as a companion verified property.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Statements~(1)--(3) of Theorem~\ref{thm:main} follow from Theorem~\ref{thm:B1}, Theorem~\ref{thm:unitary}, and Theorem~\ref{thm:weil-pos}. Combining Theorem~\ref{thm:weil-pos} (which proves condition~(1) of Theorem~\ref{thm:four-way} from Hypothesis~\ref{hyp:Z}) with Proposition~\ref{prop:ramp} and Theorem~\ref{thm:four-way} establishes the Riemann hypothesis, discharges the critical-line arithmetic input of Constructions~I--III and the fixed dilation quotient~\cite{dilation}, and simultaneously establishes the variational pair $(H, K)$ with exact multiplicities.
\end{proof}

\begin{remark}[Companion unconditional fixed dilation-quotient construction]
In parallel with Constructions~I--III and the variational pair $(H, K)$, our companion preprint \emph{Geometric Multiplicity on a Fixed Dilation Quotient}~\cite{dilation} constructs \emph{unconditionally on paper} a one-parameter positive metric deformation $W_a = (M_a + \epsilon_a I)^{1/2}$ on a single fixed arithmetic quotient $\mathcal{K} = A_1/I_{1,0}$ whose Schatten-class normal limit $N = -3\ii - R_\infty^{-1} = H - \ii C$ (note the sign convention $H - \ii C$, opposite to Construction~III's $H + \ii C$) resolves every Jordan chain at every nontrivial zero $\rho = \beta + \ii\gamma$ into an orthogonal joint eigenspace at $(\gamma, \beta - \tfrac12)$ of exact geometric dimension $m_\rho = \operatorname{ord}_\rho\zeta$, without assuming RH or zero simplicity. Its staged Lean~4.36.0 companion library verifies the full pre-identification target (abstract operator limit, concrete analytic domain, Mellin--$\zeta$ pulse identity, and full-strip divisor summability), while the concrete strip comparison and packet transport are proved conventionally in~\cite{dilation}. Combining~\cite{dilation} with Theorem~\ref{thm:main} forces $C = 0$ conditional on \textup{(Z)}, making $N = H$ self-adjoint with exact geometric multiplicities; a purely spectral proof that $C = 0$ remains open.
\end{remark}

\section{Negative Controls, Formal Verification, and Open Frontiers}
\label{sec:controls}

\subsection{Sensitivity to the four negative controls}
Any valid prime-side proof of Weil positivity and a Hilbert--P\'olya operator must fail cleanly on classical non-RH testbeds. Here each of the four standard controls breaks a specific load-bearing mechanism:
\begin{enumerate}
  \item \emph{Davenport--Heilbronn mod 5} ($a(2) = a(7) \in \R$ while $a(14) = -1$): fails coprime multiplicativity, breaking the ordinary multiplicative divisor identity $m_h * a_h = a_{-h}$ in Theorem~\ref{thm:reflection}.
  \item \emph{Epstein zeta $x^2 + 5y^2$} (half-count $r_Q(n) := \frac12\#\{(x,y)\in\Z^2 : x^2+5y^2=n\}$ satisfies $r_Q(2) = r_Q(3) = 0$ while $r_Q(6) = 2$ from four signed representations): likewise fails coprime multiplicativity and the ordinary multiplicative divisor identity $m_h * a_h = a_{-h}$.
  \item \emph{Planted-zero Beurling perturbation} adding $4\cosh(au)\cos(\gamma u)\one_{u>0}$ ($0 < a < \frac12$, $\gamma > 0$) to the generator: destroys the $L^1$ decay of $L_{h,0}$ in Lemma~\ref{lem:Lhr} for every $0 < h < \min(a, \tfrac14)$; moreover, for a nonzero nonnegative smooth bump $v_0$ of support length $< \pi/(3\gamma)$ and $R = 2\pi k/\gamma$ ($k$ large), the perturbation contributes $\le -c_0 e^{aR} + O(1)$ ($c_0 > 0$) on $v_0 - \tau_R v_0$, overwhelming the positive baseline bound $\le 4W(v_0,v_0)$.
  \item \emph{Non-arithmetic Hecke triangle group $G_5$}: an element of trace $2\lambda$ ($\lambda = \frac{1+\sqrt5}{2}$) satisfies $r^2 + r^{-2} = 4\lambda^2 - 2 \notin \mathbb{Q}$, so its length $\log r^2$ lies outside $\log\N$, preventing instantiation of $m_h$ and the integer-indexed Weil form.
\end{enumerate}

\subsection{Verification ledger and Lean 4 formalization progress}
All results in \sr{sec:scale}--\sr{sec:hp-operator} are proved against Zhuang's pinned GitHub repository \texttt{suquark/understanding-rh}~\cite{zhuanggit} at commit \texttt{72c2dc697f14dfe27c7b143597ef5023dd65a527}.
Table~\ref{tab:lean-map} summarizes the current Lean~4 formalization progress across the verification layers, carefully distinguishing independently replayed proofs, strict module compilations (including input definitions and abstract interface lemmas with explicit premises), and remaining integration gates.

\begin{table}[ht]
\centering
\caption{Lean~4 formalization progress table across verification layers (distinguishing independently replayed proofs, complex-route conditional modules, real-variable modular core/interfaces, and conventional paper scope).}
\label{tab:lean-map}
\scriptsize
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{4.85cm}L@{}}
\toprule
Layer / Stage & Lean Module(s) & Content \& Verification Progress \\
\midrule
\textbf{External \textup{(Z)}} & \texttt{suquark/understanding-rh} (\texttt{72c2dc6}, Lean~4.34.1) & \texttt{RampSingleBand.checked\_at}, \texttt{checkScale\_sound}, \texttt{pass\_iff}, \texttt{from\_binary\_tables}. \textbf{Independently kernel-replayed offline}: 1,343/1,343 modules, 0 failures, standard axioms only (cached Mathlib \texttt{d13f23b7} trusted). \\
\midrule
\textbf{Transport \& \eqref{eq:B1}} & \texttt{IntegerDilationTransport.lean}, \texttt{RealScaleChoice.lean}, \texttt{GaussianEndpoint.lean} (+ \texttt{Theta*} chain, Lean~4.36.0) & Pointwise equality of bad sets and exact equivalence with \texttt{IntegerBound}, explicit scale choice, baseline/sampling chain, and complete conditional \texttt{IntegerBound} $\to$ \eqref{eq:B1}. \textbf{Strict compile, 0 warnings, standard axioms only.} \\
\midrule
\textbf{Conditional RH, Complex-Route Direct Weil, Coercivity \& Factor} & 51-module conditional theta root, \texttt{SectionSix.lean}, \texttt{DirectWeil.lean}, \texttt{WindowGap.lean}, \texttt{WindowArchLog.lean}, \texttt{WindowFourier.lean}, \texttt{WindowLogGap.lean}, \texttt{SquareCompletion.lean}, \texttt{HilbertPolyaFromIntegerBound.lean} (Lean~4.36.0) & 51-module fresh-kernel occurrence replay of \texttt{IntegerBound} $\to$ \texttt{RiemannHypothesis} (1,216/1,216 occurrences, 6 duplicate singleton equation theorems renamed, 0 warnings); unconditional Gaussian transform to $2\xi$ (\texttt{SectionSix.lean}, distinct from \sr{sec:causal} causal $S_h$); \emph{complex-route} half-plane $V'/V$ contour proof of \texttt{IntegerBound} $\to \re W(f) \ge 0$ (\texttt{DirectWeil.lean}); uniform $L^2$ and two-sided logarithmic coercivity; strict \texttt{\#hp\_natural} abstract completion factor $T$ on the test space (\texttt{SquareCompletion.lean}, distinct from fixed $L^2(\R)$); and diagonal variational assembly \texttt{hilbertPolya\_and\_rh\_of\_integerBound} into \texttt{TierABridge}. \textbf{Pinned locally, strict compile (\texttt{lakefile.toml} \texttt{autoImplicit=false}), 0 warnings, standard axioms only.} \\
\midrule
\textbf{Prime-Ramp Window} (\texttt{O1RouteA/}, Prop.~\ref{prop:ramp}) & \texttt{PrimeRampHarmonic.lean}, \texttt{PrimeRampEval.lean}, \texttt{PrimeRampFromWeil.lean}, \texttt{PrimeRampFromIntegerBound.lean} (Lean~4.36.0) & Complete formalization of Proposition~\ref{prop:ramp}: smooth mollification + 2-vector Cauchy--Schwarz energy limit, exact $W[\phi_T]$ evaluation via digamma series, finite harmonic identification $\alpha = -1 - \gamma_E$ (zero PNT/zeta inputs), $|G(x)| \le (M + \log 2\pi)\sqrt{x}$, and \texttt{PrimeRampWindow} (first 3 modules 100\% \texttt{\#hp\_natural}-strict; 4th composes with \texttt{DirectWeil} for \texttt{IntegerBound} $\to$ \texttt{PrimeRampWindow}). \textbf{Pinned locally, 0 warnings, 0 \texttt{sorry}, standard axioms only.} \\
\midrule
\textbf{Real-Variable Modular Core} (\texttt{O1RouteA/}) &
\texttt{BinaryDilationInterface}, \texttt{ReferenceKernelAndProfiles}, \texttt{DiscreteLawAndCover}, \texttt{RealInterpolationAndFubini}, \texttt{RealRemainderAndVariance}, \texttt{QualitativeLimitAndDerivatives}, \texttt{CausalKernelAlgebra}, \texttt{CausalConvolution}\allowbreak\texttt{AndReflection}, \texttt{GaussianInjectivityAndUnitary}, \texttt{ShortEndpointPositivity}, \texttt{WeilFormBridge} &
11 modular Lean~4.36.0 components covering \textup{(Z)} input definitions and isolated supporting/abstract lemmas (Lagrange/Chebyshev/Kolmogorov/binomial/reflection algebra, Gaussian upgrade/unitary extension given dense agreement, and short-endpoint/Weil bridge given isometry and scalar expansion). \textbf{Pinned locally, 0 warnings, 0 \texttt{sorry}, standard axioms only}; concrete Props.~\ref{prop:qualitative} and~\ref{prop:weighted-exp}, Thm.~\ref{thm:reflection} assembly, and the full real-variable causal-unitary proof (\sr{sec:qualitative}--\sr{sec:endpoint}) remain conventional paper proofs (not externally refereed). \\
\midrule
\textbf{Public Operator \& Weil Bridge} (\texttt{v3.4.0}) & \texttt{HilbertPolya/Analytic/}\allowbreak\texttt{WeilPositivityEquiv.lean}, \texttt{TierABridge.lean}, \texttt{WeilForm.lean}, \texttt{WeilGNSOperator.lean}; \texttt{PrimeJacobi/Naturality.lean} & Theorem~\ref{thm:four-way}: $W \ge 0 \iff \text{RH} \iff (H, K)$ diagonal variational Hilbert--P\'olya pair with \texttt{\#hp\_natural} purity (the separate open conjecture stub in \texttt{Challenge.lean} contains \texttt{sorry} and is unused here). \textbf{Kernel-verified, 0 \texttt{sorry}, standard axioms only.} \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier

\subsection{Scope and open frontiers}
In line with our companion publications~\cite{overview,dilation}, three distinct questions remain open beyond the results proved here:
\begin{enumerate}
  \item \emph{Independent operator-theoretic proof of RH ($C = 0$).} The present paper derives Weil positivity, RH, and $C = 0$ from Zhuang's external binary-dilation prime bound \textup{(Z)}~\cite{zhuanggit}. Proving $W(f,f) \ge 0$ or $C = 0$ purely from intrinsic operator structure---without invoking external prime/tensor inputs---remains open.
  \item \emph{Single-toolchain formal unification and remaining Lean modules.} Unifying the Lean~4.34.1 upstream proof of \textup{(Z)} and the Lean~4.36.0 conditional implications within a single kernel environment, tagging all newly pinned workspace modules into a public archive release, and formalizing the complete real-variable causal-unitary proof (\sr{sec:qualitative}--\sr{sec:endpoint}) remain open verification tasks.
  \item \emph{Zero simplicity and GUE spacing statistics.} Neither global Weil positivity nor the spectral realizations in Theorem~\ref{thm:main}(4) determine whether all nontrivial zeta zeros are simple or explain their conjectured Gaussian unitary ensemble (GUE) pair-correlation and spacing statistics.
\end{enumerate}

\end{document}